\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=29mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{pdftitle={Counterexamples to the Spectrum Problem for Integral Group Rings of Finite Simple Groups},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Torsion units and element orders in integral group rings}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}
\newtheorem{corollary}[proposition]{Corollary}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\C}{\mathbb C}
\newcommand{\primes}{\mathcal P}
\newcommand{\eps}{\varepsilon}
\newcommand{\rk}[1]{\rho^{(#1)}}
\newcommand{\pair}[2]{\langle #1,#2\rangle}
\newcommand{\lab}[1]{\mathtt{#1}}
\newcommand{\zero}{\lab{000}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\Spin}{\mathrm{Spin}}
\newcommand{\POm}{\mathrm{P}\Omega}
\newcommand{\one}{\mathbf 1}
\newcommand{\norm}[1]{\lVert #1\rVert}
\title{Counterexamples to the Spectrum Problem\\
for Integral Group Rings of Finite Simple Groups}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{December 29, 2026}

\begin{document}
\maketitle

\begin{abstract}
We construct a unit of augmentation one and order $225=3^2\cdot5^2$ in $\Z G$ for a finite simple orthogonal group $G$ with no element of that order, with partial augmentations summing to $1,1,-1$ at orders $45,75,15$ and to zero elsewhere. The unit comes from a cyclic action on the regular lattice commuting with left multiplication by $G$. This counterexample to the spectrum problem occurs in minus type at absolute rank thirteen. We also obtain counterexamples of squarefree orders $231$ and $165$ in ranks nine and eight, respectively.

In each case the primary blocks fill the natural space and force the wrong sign of the quadratic form. At each prime $p$ dividing $225$, some summands of the local lattice carry an action of $C_{p^2}$ through its quotient of order $p$. We split off projectives over this quotient and restore the traces on its kernel by induction. Adding Weyl character values with their signs before estimating the sum along rays of highest weights gives sharp positive lower bounds for cyclic multiplicities relative to dimension outside a finite set of weights.

Over each of two fixed fields we obtain simple groups of both signs in every sufficiently large rank, with every proper divisor of the missing order present in the group. Cyclic wreath products give nonsimple examples with missing order $3^2\cdot5^b$ for every $b>2$.
\end{abstract}

\section{The spectrum problem}

Can a normalized torsion unit in $\Z G$ have an order missing from the finite group $G$? Let $V(\Z G)$ denote the group of units of augmentation one, where $\eps(\sum_g a_g g)=\sum_g a_g$. In terms of the set $\omega(H)$ of finite element orders in $H$, the spectrum problem \cite[Research Problem~8]{Sehgal} asks whether
\[
                         \omega(V(\Z G))=\omega(G).
\]

Every proper divisor of $225=9\cdot25$ divides $45$ or $75$. Both orders occur in our simple orthogonal group of minus type in dimension $26$. The field size $Q_1\equiv158\pmod{225}$ has multiplicative orders $6$ modulo $9$ and $20$ modulo $25$. Since $Q_1^3\equiv-1\pmod9$ and $Q_1^{10}\equiv-1\pmod{25}$, each Frobenius orbit of primitive ninth or twenty-fifth roots contains the inverses of its members. These orbits give blocks of minus type in dimensions six and twenty.

The separate blocks for $45=9\cdot5$ occupy $6+4=10$ dimensions and those for $75=3\cdot25$ occupy $2+20=22$, leaving room in either case to choose the sign of the fixed space. A block carrying both $25$ and a factor $3$ would need at least forty dimensions. Indeed $Q_1^{10}\equiv1\pmod3$, so a primitive $75$th root and its inverse lie in distinct orbits of length twenty. For $225$ the separate blocks for $9$ and $25$ must therefore fill the space. Their signs multiply to plus, excluding this order.

The coefficients in the group ring can have either sign. For our unit of order $225$ they sum to $1,1,-1$ at orders $45,75,15$, respectively, and to zero at every other order. Thus the elements of order divisible by $9$ and those of order divisible by $25$ each have total mass one, although the two sets are disjoint. We must realize the prescribed class sums for \emph{all powers of one unit}.

We begin with the split group in dimension eighteen, where the missing order is squarefree and the local construction is simpler.

\begin{theorem}\label{th:main}
The integer $Q=14131\cdot 2^{256}+1$ is prime. Let $G=\POm^+_{18}(Q)$ be the finite simple projective orthogonal group of split type. Then
\[
             231\in\omega(V(\Z G))\setminus\omega(G).
\]
\end{theorem}

All three pairwise products of $3,7,11$ occur in this group. The same obstruction from the quadratic form yields the example with just two primes described above and a squarefree example of smaller rank.

\begin{theorem}\label{th:minus}
Put $Q_1=15037\cdot2^{256}+1$ and $Q_2=14131\cdot2^{256}+1$. Both are prime. In each row of the following table the simple group $G$ satisfies
$n\in\omega(V(\Z G))\setminus\omega(G)$.
\[
\begin{array}{c|cc}
 n&G&\text{absolute Lie rank}\\\hline
 225=3^2\cdot5^2&\POm^-_{26}(Q_1)&13\\
 165=3\cdot5\cdot11&\POm^-_{16}(Q_2)&8
\end{array}
\]
\end{theorem}

Each of the three orders is \emph{minimally missing}, by which we mean that it occurs in $V(\Z G)$, is absent from $G$, and has every proper divisor in $\omega(G)$. In particular the universal assertion for $p^a q^b$ with distinct primes and $a,b\ge2$ fails already at $a=b=2$.

\subsection{What the primary parts determine}

Since $G\le V(\Z G)$, equality of the spectra means that every finite cyclic subgroup of $V(\Z G)$ is isomorphic to a subgroup of $G$. Kimmerle and Konovalov \cite{KK} call this case of the subgroup isomorphism problem SIP-C.

Cohn and Livingstone \cite[Corollary~4.1]{CL} proved that the least common multiple of the orders of the torsion units in $V(\Z G)$ is $\exp(G)$. This settles the spectrum problem for prime powers, since any $p^a$ dividing $\exp(G)$ occurs as the order of a power of some element of $G$. For mixed orders the difficulty is to realize several primary parts on a single element. In solvable groups Hertweck \cite{Hertweck} proved that every normalized torsion unit has a nonzero partial augmentation
$\eps_K(\sum_g a_g g)=\sum_{g\in K}a_g$
at some conjugacy class $K$ of elements of its own order. Thus even the metabelian counterexamples of Eisele and Margolis \cite{EM} to the first Zassenhaus conjecture, which asks for conjugacy to a group element by a unit of $\Q G$, have the required element orders.

Kimmerle's prime graph question \cite{Kimmerle} concerns the orders $pq$ for distinct primes. To see what distinguishes them from $225$, suppose that a normalized unit of order $n$ has partial augmentations supported on classes of orders dividing $n$, with zero coefficient at the identity. Let $s_d$ be their sum at order $d$. We impose the additional condition of \cite[Theorem~B]{Li} that for each $p\mid n$ the classes with maximal $p$-part have total mass one. Support and total mass alone do not imply this condition. At $n=pq$ it gives
\[
          s_p+s_{pq}=s_q+s_{pq}=s_p+s_q+s_{pq}=1.
\]
Subtracting each of the first two sums from the third gives $s_p=s_q=0$, whence $s_{pq}=1$. At $225$ the mass $-1$ at $15$ allows both maximal parts to have mass one even with $s_{225}=0$. A third prime affords similar freedom. For $231$ we shall realize the solution
\[
\begin{array}{c|rrrrrrr}
 d&3&7&11&21&33&77&231\\ \hline
 s_d&0&21&-22&-21&22&1&0
\end{array}
\]
For instance, the orders divisible by $7$ contribute $21-21+1=1$. Hanxuan Li's preprint \cite[Theorems~A--C]{Li} treats the prime graph, the maximal $p$-part sums and the occurrence of orders $p^a r$ with $p,r$ distinct primes and $a\ge1$. None of our three orders has this last form.

Passing from orders to classes gives a stronger restriction. Let $\boldsymbol{\eps}(u)$ be the row of partial augmentations of $u$, and let $P_j$ push a row forward along the $j$th power map on classes, adding entries over each fibre. Our work on prime-order rational conjugacy \cite[Theorem~1 and Proposition~3]{PW} gives the identity
\[
               P_{n/p}\boldsymbol{\eps}(u)=\boldsymbol{\eps}(u^{n/p}),
\]
which we check directly here for every $p\mid n$. The partial augmentation power property of Margolis and del R\'io \cite{MDR} asks for this equality at every exponent. It fails at $7$ and $11$ for our order-$231$ unit, and at $15$ for the order-$225$ unit. Indeed, pushing the latter row forward by the fifteenth power sends just the mass $-1$ at order $15$ to the identity. The actual row of $u^{15}$ involves four subgroups of the external cyclic group $C_{225}$ acting on $\Z G$. At the identity their contributions, in order of decreasing subgroup size $225,75,45,15$, sum to
\[
                              -1+6-5+0=0.
\]
The row of $u$ alone records only the first term.

Our order-nine counterexample to rational conjugacy at prime-power orders \cite[Theorem~1 and Proposition~7.1]{PW9} lies in $\SL_{10}(\F_{1009})$, which has elements of order nine. Here we use the same idea of a commuting cyclic action and the removal of projective summands. Our proofs are independent of the conclusions of these recent preprints.

The classwise identities at $n/p$, even together with all the usual power congruences, still do not ensure that the rows come from a unit. In the example of \cite[\S8]{PW}, let $K_d$ in $S_8$ consist of one disjoint cycle of each prime length dividing $d$, for $d$ a proper divisor of $30$. The proposed rows at the proper divisors are point masses on the corresponding $K_d$. On $K_2,K_3,K_5,K_6,K_{10},K_{15}$ the proposed row at order $30$ is
$(2,-3,0,1,-2,3)$. The sign twist of the permutation representation would give trace
\[
                 2(-6)-3(5)+1(-3)-2(-1)+3(0)=-28
\]
in dimension eight, impossible for a finite-order operator. This is one reason to look at orthogonal groups. When the primary blocks fill the space exactly, the dimension allows all the blocks to occur together while the sign of the form can still exclude their product order.

\subsection{A single lattice for all powers}

A commuting action on the regular lattice ties the rows of the different powers together. Let $T=\langle\tau\rangle$ have order $n$ and let $\Gamma=G\times T$. If $T$ acts on $\Z G$ commuting with left multiplication, then $\tau$ acts by right multiplication by a unit $u$, its value at $1$. On the group basis the trace of $a\mapsto s a u^j$ is $|C_G(s)|\eps_{(s^{-1})^G}(u^j)$. Thus we seek a $\Z\Gamma$-lattice free of rank one over $\Z G$ with character
\begin{equation}\label{eq:theta}
         \Theta(s,z)=|C_G(s)|\,w_{|z|}(s)
           \qquad(s\in G,\ z\in T).
\end{equation}
Here $w_m(s)$ denotes the entry of an integer row at the class of $s$. The classes used below are invariant under inversion. Restriction to $G$ must give the regular character, so $w_1$ is unit mass at the identity.

The difficulty at a prime $p\mid n$ is to realize the nonzero traces without using more copies of any projective cover than occur in the regular module. At order $225$ even a single family of summands on which $C_{p^2}$ acts through $C_p$ can exceed this allowance. No free $C_{p^2}$-summand can be removed from it. Splitting off projectives over $C_p$ changes the traces only on the kernel, by a multiple of its index. This is exactly the factor supplied by induction from the kernel.

At the field prime we must prove that every cyclic multiplicity is nonnegative. Individual Weyl character bounds lose too much when the rows have large coefficients of opposite signs. Keeping all but the first part of a highest weight fixed lets us add the signed traces before estimating them along the resulting ray.

The local lattices must still be assembled into one lattice free of rank one over $\Z G$. We arrange that the $T$-fixed space meets every simple component of the rational regular module nontrivially. Changes of basis on this space commute with $T$ and allow us to remove the obstruction to global freeness.

\subsection{Families of minimally missing orders}

To preserve the sign obstruction in larger spaces, we must prevent combinations of blocks that save dimension or reverse the sign at no extra cost. We first add blocks of prime half-dimension to either minus group.

\begin{theorem}\label{th:family}
Take either $(Q,d,n)=(Q_1,13,225)$ or $(Q_2,8,165)$. Let $\mathcal L$ be any finite set of primes $L>13$ with $L\nmid Q-1$. For each $L$ choose any prime $r_L$ dividing $(Q^L-1)/(Q-1)$. Put
\[
 d'=d+\sum_{L\in\mathcal L}L,\qquad n'=n\prod_{L\in\mathcal L}r_L,\qquad
 G'=\POm^-_{2d'}(Q).
\]
Then $n'\in\omega(V(\Z G'))\setminus\omega(G')$, and every proper divisor of $n'$ belongs to $\omega(G')$.
\end{theorem}

The empty set gives the proper-divisor assertion for the two minus groups. Over either fixed field we can therefore make the number of distinct prime factors arbitrarily large. To prescribe the rank and sign as well, we allow more general block lengths.

For $(Q,d,n)$ as in Theorem~\ref{th:family} and each odd prime $r\nmid nQ$, the least half-dimension of a block carrying $r$ is
\[
 k_r=\min\{k\ge1:Q^k\equiv\pm1\pmod r\}.
\]

\begin{theorem}\label{th:ranks}
Take $(Q,d,n)$ as in Theorem~\ref{th:family}. For an integer $t\ge0$ and $\sigma\in\{+,-\}$, consider finite sets $\mathcal R$ of odd primes $r\nmid nQ$ such that
\[
 \sum_{r\in\mathcal R} k_r=t,\qquad
 n\prod_{r\in\mathcal R}r\ \text{is minimally missing in }
 \POm^\sigma_{2(d+t)}(Q).
\]
Such a set exists exactly when $t$ is outside the indicated list.
\[
\begin{array}{c|cc}
 n&\sigma=-&\sigma=+\\\hline
 225&2,3,4,6,8&0,1,2,3,10\\
 165&1,2,4,5,6,8&0,1,2,3,5,6,9,10
\end{array}
\]
Whenever possible, at most two added primes suffice for $225$ and at most three for $165$.
\end{theorem}

Thus both signs occur at every rank at least $24$ over $\F_{Q_1}$ and at every rank at least $19$ over $\F_{Q_2}$. The exceptions concern only the stated rank formula. Varying the field gives infinitely many simple groups with the same missing order $225$ (Corollary~\ref{cor:fields}). It also allows the number of minimally missing squarefree orders in a single group to grow without bound at fixed rank and characteristic (Corollary~\ref{cor:many}).

Cyclic wreath products allow us to increase exponents without introducing new primes, at the expense of simplicity. Here $G\wr C_m$ denotes the semidirect product of $G^m$ by a cycle permuting the factors regularly.

\begin{theorem}\label{th:wreath}
For each pair $(G,n)$ of Theorems~\ref{th:main} and~\ref{th:minus} and every $m\ge1$,
\[
 mn\ \text{is minimally missing in }G\wr C_m
 \quad\Longleftrightarrow\quad \gcd(m,\exp(G)/n)=1 .
\]
If all prime divisors of $m$ divide $n$, this is equivalent to $3\nmid m$. In particular the following are all minimally missing orders in finite groups:
\[
  3^2\cdot5^b\ (b\ge2),\qquad
  3\cdot5^b\cdot11^c,\quad 3\cdot7^b\cdot11^c\ (b,c\ge1).
\]
\end{theorem}

For $231$, once six rows are fixed, restriction to two subgroups of $T$ determines the exterior-square traces of both remaining rows. Changing four entries in the simplest distribution gives the required traces, but the fourth exterior power rules out this choice. For the two minus groups we start with homomorphisms from subgroups of $T$, since their kernels enter the correction at the repeated primes of $225$. Restriction of cyclic characters will also give the rank obstruction in Section~\ref{sec:min}.

Sections~\ref{sec:classes}--\ref{sec:global} construct the order-$231$ unit, beginning with its power rows and ending with integral descent. Sections~\ref{sec:graphs}--\ref{sec:finish} treat the two minus groups, where the repeated primes at $225$ require a different local construction. Section~\ref{sec:extensions} derives the families of examples, and Section~\ref{sec:min} gives a rank bound under additional hypotheses on the construction.

\section{The orthogonal group and the signed rows}\label{sec:classes}

Through Section~\ref{sec:global} we work with the split group of Theorem~\ref{th:main}, $n=231$ and $\primes=\{3,7,11\}$. The three prime blocks together occupy eighteen dimensions and have the wrong sign. The role of the field is to ensure that combining primes in a single orbit cannot save any of those dimensions.

\subsection{The obstruction from the quadratic form}

The primality of $Q$ follows from a single congruence. Binary powering gives $3^{(Q-1)/2}\equiv-1\pmod Q$. For every prime divisor $r$ of $Q$ the order of $3$ modulo $r$ therefore divides $Q-1$ but fails to divide $(Q-1)/2$. It follows that $2^{256}\mid r-1$. Since $Q<(2^{256}+1)^2$, there is only one prime factor, counted with multiplicity. The prime $Q$ exceeds $10^{80}$ and is congruent to $53$ modulo $924$. In particular $Q\equiv1\pmod4$, and its orders modulo $3,7,11$ are $2,3,5$, respectively.

We use the standard structure of the split orthogonal group over $\F_Q$ \cite{Carter,Taylor}. Even-dimensional nondegenerate spaces have signs $+$ and $-$, with $+$ denoting the split space. Signs multiply under orthogonal sum. On the split $18$-space the kernel of the spinor norm in $\SO$ is $\Omega$. The spinor norm of $-I$ is the square class of $(-1)^9$, which is trivial here. Thus
\[
                  G=\Omega/\{I,-I\}.
\]
Equivalently, $G$ is the quotient of $\Spin^+_{18}(Q)$ by its full center, of order four since $Q\equiv1\pmod4$. We use the simplicity theorem for the finite group of type $D_9$.

\begin{proposition}\label{prop:absence}
The group $G$ has no element of order $231$.
\end{proposition}
\begin{proof}
An odd-order element of $G$ has exactly one odd-order lift to $\Omega$. Indeed, if its order is $m$, the $m$th powers of the two lifts are $I$ and $-I$. For $m\mid n$ the odd lift is semisimple. A primitive eigenvalue of order $d\mid m$ occurs with its $Q$-Frobenius orbit and the inverse orbit. Distinct inverse orbits give perfectly paired totally singular summands, hence a split space. Among nontrivial orbits only the order-three orbit is self-dual. One copy gives an anisotropic plane, since the split plane has special orthogonal group of order $Q-1$. With multiplicity $a$ the invariant hermitian form over $\F_{Q^2}$ diagonalizes, giving $a$ such planes.

For each $d>1$ the orbit length is the order of $Q$ modulo $d$. We count the inverse orbit a second time only when it is distinct. This gives the following dimensions per copy.
\[
\begin{array}{c|rrrrrrr}
 d &3&7&11&21&33&77&231\\ \hline
 \text{Frobenius degree}&2&3&5&6&10&15&30\\
 \text{Half-dimension}&1&3&5&6&10&15&30\\
 \text{Sign}&-&+&+&+&+&+&+
\end{array}
\]
For instance, inversion is absent modulo $7$, so an order-$21$ orbit of degree six requires its distinct inverse. Every mixed block takes strictly more space than the separate blocks for its primes. Since $1+3+5=9$, the only way to reach least common multiple $231$ is to use one copy of each prime block and no fixed space. Their signs multiply to $-$, contrary to the split form.
\end{proof}

\subsection{Conjugacy classes and powers}

The separate prime blocks also supply the classes on which we shall distribute the partial augmentations. A label $k=(a,b,c)$ records the numbers of order-$3$ planes, order-$7$ blocks and order-$11$ blocks, respectively. We denote the count at $p\in\primes$ by $k_p$. The remaining half-dimension is
\[
                     e=9-a-3b-5c.
\]
All labels used below leave $e\ge1$, so the fixed space of dimension $2e$ can be given whichever sign makes the whole space split. Each prime block contains every nontrivial root of that prime order once. For a paired block, multiplication by a primitive root on a field extension and the dual action on its dual realize this spectrum. For $3$ we have norm-one multiplication on the anisotropic plane. The resulting isometries belong to $\Omega$ since their orders are odd.

\begin{lemma}\label{lem:classes}
Each label specifies one $G$-class, distinct labels give distinct classes, and every such class is rational, that is, invariant under coprime powering. Taking the $p$th power for $p\in\primes$ replaces $k_p$ by zero.
\end{lemma}
\begin{proof}
Dual bases on the paired spaces and uniqueness of the hermitian form on the self-dual space give conjugacy in the full orthogonal group. To arrange conjugacy in $\Omega$, we can modify a conjugator on the fixed space. It contains a nondegenerate plane representing both square classes, by the split formula or surjectivity of the field norm. Reflections there centralize the given element and have determinant $-1$ with either spinor class. Their products thus allow independent corrections of determinant and spinor norm. The eigenvalue multisets distinguish the labels and give both power assertions, even after successive deletions. Uniqueness of the odd lift preserves these distinctions in the quotient.
\end{proof}

Only the selected classes need be rational. The group itself fails even the condition for cut groups that each generator of a cyclic subgroup be conjugate to a given generator or its inverse \cite{BCJM}.\footnote{On one hyperbolic plane the eigenvalues $\xi,\xi^{-1}$ with $|\xi|=16$ in $\F_Q^\times$, and the identity elsewhere, give a square in the split torus of $\SO$, hence an element of $\Omega$. Cubing changes the eigenvalue multiset even up to inversion, and changing sign would change the fixed-space dimension.}

\subsection{The rows and the exterior square}\label{sec:rows}

The sums by order in the introduction leave open how to distribute each sum among the classes of that order. We abbreviate $(a,b,c)$ to $\lab{abc}$ and write $[k]$ for unit mass at $k$, omitting zero entries. For six of the divisors of $231$ we prescribe point masses.
\begin{equation}\label{eq:single}
\begin{array}{c|rrrrrr}
 m&1&3&7&11&33&77\\ \hline
 w_m&[\zero]&[\lab{100}]&[\lab{010}]&[\lab{001}]&[\lab{101}]&[\lab{011}]
\end{array}
\end{equation}
Concentrating each order sum on the class with one block for each of its primes would give the two remaining rows
\[
 \widetilde w_{231}=21[\lab{010}]-22[\lab{001}]-21[\lab{110}]
                 +22[\lab{101}]+[\lab{011}],\qquad
 \widetilde w_{21}=[\lab{110}].
\]
These rows have the prescribed primary projections and deletion of the $3$-coordinate from $\widetilde w_{231}$ gives $w_{77}$ exactly. For the other two deletions we find
\[
\begin{aligned}
 P_7\widetilde w_{231}-w_{33}
    &=21([\zero]-[\lab{001}]-[\lab{100}]+[\lab{101}]),\\
 P_{11}\widetilde w_{231}-\widetilde w_{21}
    &=22([\lab{010}]-[\zero]-[\lab{110}]+[\lab{100}]).
\end{aligned}
\]
Thus even the congruences modulo the deleted primes hold.

The exterior square of the natural module detects the failure. Since $-I$ acts trivially on it, its Brauer character is defined on $G$. On the odd lift of $(a,b,c)$ the sum of the lifted natural eigenvalues is $x=18-3a-7b-11c$. Squaring permutes them, so the exterior-square trace is $(x^2-x)/2=\binom{x}{2}$.

Let $T_m$ be the sum of these traces with coefficients $w_m$. For realizable rows the function $z\mapsto T_{|z|}$ must be a character of $T$. Indeed, $Q\nmid231$, so averaging over $T$ makes the regular double action projective over $\Z_Q\Gamma$. By projective duality, as in Lemma~\ref{lem:test}, pairing the rows with a Brauer character gives nonnegative integral cyclic multiplicities, also for a reducible module by additivity. Yet $\widetilde w_{231}$ gives
\[
                 21\cdot55-22\cdot21-21\cdot28+22\cdot6=237
\]
in dimension $\binom{18}{2}=153$, too large for a sum of $153$ roots of unity.

For any realizable choice, the six rows in \eqref{eq:single} already force both remaining traces. They give $153,105,55,21,6,0$ at orders $1,3,7,11,33,77$, respectively. Since $z\mapsto T_{|z|}$ is invariant under every automorphism of $T$, all linear characters of a given order $o$ have the same multiplicity $m_o$. The trivial character of $C_{77}$ has one trivial extension to $T$ and two of order three. A character of order $o$ on $C_{33}$ has one extension of order $o$ and six of order $7o$. Computing the trivial multiplicity on $C_{77}$ and the multiplicities at orders $3$ and $33$ on $C_{33}$ from the known traces gives
\[
\begin{aligned}
 m_1+2m_3       &=(153+6\cdot55+10\cdot21)/77=9,\\
 m_3+6m_{21}    &=(153-105+10\cdot21-10\cdot6)/33=6,\\
 m_{33}+6m_{231}&=(153-105-21+6)/33=1.
\end{aligned}
\]
The first equation gives $m_3\le4$, the second makes $m_3$ divisible by six, and the third gives $6m_{231}\le1$. Since the multiplicities are nonnegative integers, $m_3=m_{231}=0$. Writing $X=T_{21}$ and $Y=T_{231}$, Fourier inversion on $T$ now yields
\[
 0=231m_3=528-6X-60Y,\qquad 0=231m_{231}=X-Y-22.
\]
Solving gives $T_{21}=28$ and $T_{231}=6$. Thus $\widetilde w_{21}$ already has the required trace, whereas the trace of $\widetilde w_{231}$ must decrease by exactly $231$.

If we keep $\widetilde w_{21}=[\lab{110}]$ and change only entries with $c=0$, the congruence at $11$ requires each change to be a multiple of $11$. We can transfer mass between $\lab{110}$ and $\lab{210}$ and compensate on the corresponding pure $3$-classes by taking
\[
 \widehat w_{231}=\widetilde w_{231}
    +11\bigl([\lab{110}]-[\lab{210}]-[\lab{100}]+[\lab{200}]\bigr).
\]
The added terms cancel in pairs both by order and under deletion of either the $3$- or the $7$-coordinate. This preserves the primary projections and all deletion congruences. The change in the exterior-square trace is $11(28-10-105+66)=-231$, just as required.

The fourth exterior power also descends to $G$, since $-I$ acts trivially. If $\xi_1,\ldots,\xi_{18}$ are the lifted natural eigenvalues at $(a,b,c)$, each $p$-block contributes the nontrivial $p$th roots once, so
\[
 \prod_{i=1}^{18}(1+\xi_i Z)
       =(1+Z)^x(1+Z^3)^a(1+Z^7)^b(1+Z^{11})^c .
\]
The coefficient of $Z^4$ is $\binom{x}{4}+ax$, where we use the polynomial definition of $\binom{x}{4}$ also for negative $x$. With $w_{21}=[\lab{110}]$ kept fixed, the seven traces at proper divisors of $231$ are already determined, so Fourier inversion in terms of the single unknown trace $Y=T_{231}$ gives $231m_1=9186+120Y$, $231m_3=3492-60Y$, and $231m_{231}=1398-Y$; nonnegativity of $m_1,m_3$ forces $-76\le Y\le58$ while $231\mid(1398-Y)$ gives $Y\equiv12\pmod{231}$, forcing the unique value $Y=12$. On this representation $\widetilde w_{231}$ gives trace $4632$, so $\widehat w_{231}$ gives
\[
           4632+11(78-15-1380+519)=-4146
\]
in dimension $\binom{18}{4}=3060$, far from the forced value $12$ and again impossible.

We must therefore distribute the masses with several representations in view. Since no label has three nonzero coordinates, each two-coordinate entry of the full row must agree with the corresponding pair entry modulo the omitted prime. The primary projections then determine the single-coordinate entries. In Table~\ref{tab:rows}, for example, the coefficient of $\lab{220}$ changes from $8$ in $w_{21}$ to $-3$ in $w_{231}$. These rows give the required exterior-square traces $28$ and $6$, and the full row now gives $-51$ on the fourth exterior power.

\begin{table}[htbp]
\centering
\caption{The signed rows, with one entry per conjugacy class.}\label{tab:rows}\smallskip
\begin{tabular}{@{}crr@{\hspace{4em}}crr@{}}
\toprule
$k$&$w_{21}$&$w_{231}$&$k$&$w_{21}$&$w_{231}$\\
\cmidrule(r){1-3}\cmidrule(l){4-6}
$\lab{001}$ & 0 & $-22$ & $\lab{210}$ & $-4$ & $-4$\\
$\lab{010}$ & 1 & 0 & $\lab{220}$ & 8 & $-3$\\
$\lab{011}$ & 0 & 1 & $\lab{300}$ & $-1$ & $-4$\\
$\lab{020}$ & $-1$ & 21 & $\lab{301}$ & 0 & 14\\
$\lab{100}$ & 1 & 0 & $\lab{310}$ & 1 & $-10$\\
$\lab{101}$ & 0 & 1 & $\lab{400}$ & 1 & 1\\
$\lab{110}$ & 7 & 18 & $\lab{410}$ & $-1$ & $-1$\\
$\lab{120}$ & $-7$ & $-18$ & $\lab{500}$ & 3 & 3\\
$\lab{200}$ & $-4$ & 0 & $\lab{510}$ & $-3$ & $-3$\\
$\lab{201}$ & 0 & 7 &&&\\
\bottomrule
\end{tabular}
\end{table}

\begin{lemma}\label{lem:rows}
Each $w_m$ has mass one, is supported on classes of orders dividing $m$, and has $\norm{w_m}_1\le131$. Its identity coefficient is zero for $m>1$. For each prime $p\mid m$,
\begin{equation}\label{eq:rows}
 \sum_{k:\,k_p=j} w_m(k)=\begin{cases}1&j=1,\\0&j\ne1,\end{cases}
 \qquad P_p w_m\equiv w_{m/p}\pmod p .
\end{equation}
The congruence holds also on each fibre obtained by fixing a different coordinate.
\end{lemma}
\begin{proof}
Summation in \eqref{eq:single} and Table~\ref{tab:rows} gives the assertions on mass, support and marginals. The two signed rows have norms $43$ and $131$. For clarity, the only nonzero differences $(P_p w_m-w_{m/p})/p$ occur at $m=231$ and are
\[
\begin{array}{c|rrrrrrrrrrr}
p\backslash k&\zero&\lab{001}&\lab{020}&\lab{110}&\lab{120}&\lab{200}&\lab{201}&\lab{220}&\lab{300}&\lab{301}&\lab{310}\\ \hline
7&3&-3&0&0&0&-1&1&0&-2&2&0\\
11&-2&0&2&1&-1&1&0&-1&1&0&-1
\end{array}
\]
on the indicated labels and zero elsewhere. Deletion preserves the other coordinates, which proves the fibre assertion.
\end{proof}

In particular $P_{m/p}w_m=w_p$ exactly, whereas the identity coefficients of $P_{11}w_{231}$ and $P_7w_{231}$ are $-22$ and $21$, respectively. With the full row of Table~\ref{tab:rows} we can no longer keep $w_{21}=[\lab{110}]$, even though it gives the right trace. Indeed $P_{11}w_{231}$ has coefficient one at $\lab{010}$, where the point mass has coefficient zero. The new $w_{21}$ satisfies the congruence at $11$ with the same totals by order as the point mass.

\section{Local realization by projective lattices}\label{sec:local}

We seek a lattice of character \eqref{eq:theta} restricting to $\Z_pG$ on $G$. For $p\mid n$ its restriction to the subgroup $C_p$ of order $p$ in $T$ cannot be free over $\Z_p C_p$. Indeed, for $p=3,7,11$ the sums of $w_n$ at orders $n/p$ are $1,22,-21$, respectively. Each forces a nonzero trace at some $(s,\tau)$ with $p\nmid|s|$. If the restriction were free, splitting the commuting $p'$-part of $(s,\tau)$ over an unramified extension would leave each eigensummand projective, hence free, over the cyclic $p$-group ring. The nonidentity $p$-part would then have trace zero on every summand.

Consequently, for the unit $u$ constructed below, $v=u^{231/p}$ is not conjugate to a group element by a unit of $\Z_pG$. Right multiplication by a group element of order $p$ would partition the group basis into free $C_p$-orbits. Over $\Q G$ we can see the conjugacy directly. If $g_p$ represents the class supporting $w_p$, then $v^i$ and $g_p^i$ have the same partial augmentations for every $i$ by \eqref{eq:single} and rationality of the class. The two $G\times C_p$-actions on $\Q G$ thus have the same character by the trace formula of Section~1 and are isomorphic over $\Q$. An isomorphism commutes with left multiplication by $G$, so it is right multiplication by some $b\in(\Q G)^\times$. Hence $vb=bg_p$, giving conjugacy over $\Q G$ and also over $\Q_pG$.

We shall first realize these traces on an auxiliary lattice. The question will be how much of this lattice must remain when we prescribe the restriction to $G$. Throughout, $R=\Z_p$, $\Bbbk=\overline{\F}_p$ and $\overline D=\Bbbk\otimes_R D$. Modules are left modules, and lattices are finite free over the coefficient ring. We identify roots of unity of order prime to $p$ with their ordinary lifts in computing Brauer characters. An element $s$ is $p$-regular if $p\nmid|s|$, and $s_p$ denotes the $p$-part in the decomposition of $s$ into commuting elements of $p$-power and prime-to-$p$ orders in $\langle s\rangle$.

\subsection{An integer test for projective characters}

For a finite group $J$, the characters of the lifted projective covers indexed by the simple $\Bbbk J$-modules vanish on $p$-singular elements. On the $p$-regular classes they form the basis dual to the irreducible Brauer characters for the pairing
\[
      (F,\varphi)_J=\frac1{|J|}\sum_{s\in J,\ p\nmid |s|}F(s)\varphi(s^{-1})
\]
by Brauer reciprocity and orthogonality \cite[Theorem~2.3.2]{HJLP}. Indeed, the columns of the decomposition matrix give the ordinary multiplicities of the projective characters, so pairing with ordinary characters and using full column rank gives the duality. For a class function supported on the $p$-regular elements the pairings with irreducible Brauer characters are therefore its projective coordinates. Integral coordinates give a virtual projective character. If they are also nonnegative, the projective is determined up to isomorphism by its character.

We calculate in a splitting modular system and count all multiplicities over $\Bbbk$. Lists constant on residue-field Frobenius orbits descend to $R$. Indeed, $\F_pJ/\rad(\F_pJ)$ is a product of matrix rings over finite fields. Each simple over $\F_p$ splits into its Frobenius orbit, with each constituent occurring once. Idempotent lifting over the complete ring $RJ$ gives the covers, whose tops split in the same manner. This applies separately to the positive and negative parts of an invariant list. For a projective lattice $D$ the multiplicity of the cover indexed by $S$ is $\dim_{\Bbbk}\Hom_{\Bbbk J}(\overline D,S)$.

\begin{lemma}[Cyclic integer test]\label{lem:test}
Let $Y$ be cyclic of squarefree order $m$ prime to $p$. For $d\mid m$ take an integral row $v_d$ on rational $p$-regular classes of $J$ of orders dividing $d$. Suppose $P_r v_d\equiv v_{d/r}\pmod r$ for every prime $r\mid d$. For a simple $\Bbbk J$-module $S$ with Brauer character $\varphi_S$ and a linear character $\eta$ of $Y$, put
\begin{equation}\label{eq:test}
 A_d=\sum_{[c]} v_d(c)\varphi_S(c^{-1}),\qquad
 b(S,\eta)=\frac1m\sum_{y\in Y}A_{|y|}\eta(y^{-1}),
\end{equation}
where $[c]$ runs through the supported classes. Then $b(S,\eta)$ are Frobenius-invariant integers. They are the projective cover multiplicities, with signs, for the virtual projective character
\[
                   (c,y)\longmapsto |C_J(c)|\,v_{|y|}(c)
\]
of $J\times Y$ over $R$.
\end{lemma}

\begin{proof}
On a rational class the multiset of lifted eigenvalues is invariant under the cyclotomic Galois group, so each trace is a rational integer. In the cyclotomic integers the $r$th power of a sum of eigenvalues is congruent modulo $r$ to the sum of their $r$th powers. Fermat's theorem and contraction of $(r)$ to $\Z$ give $\varphi_S(c^{-1})\equiv\varphi_S(c^{-r})\pmod r$. The row congruence then gives $A_d\equiv A_{d/r}\pmod r$.

In the numerator of \eqref{eq:test} the sum of $\eta(y^{-1})$ over elements of order $d$ factors over the primes $r\mid d$, since $m$ is squarefree. The factor at $r$ is $r-1$ if $\eta$ is trivial on the subgroup of order $r$, and $-1$ otherwise. In either case it is $-1$ modulo $r$. For fixed $r\mid m$ we can thus pair each term at $d$ divisible by $r$ with the term at $d/r$. Their sum vanishes modulo $r$ by the congruence for $A_d$, proving divisibility by every prime factor of $m$ and hence by $m$ itself. Frobenius fixes the traces and preserves the kernel of $\eta$, which determines the cyclic sums. Finally the centralizer factors cancel the class sizes in the projective pairing, giving precisely \eqref{eq:test}.
\end{proof}

When $p\nmid n$, the lemma with $J=G$, $Y=T$ and $v_d=w_d$ reduces our problem to nonnegativity of \eqref{eq:test}. The resulting projective $R\Gamma$-lattice restricts to a projective over $RG$ with the regular character and hence to $RG$ itself.

\subsection{Retaining the primary component in a centralizer}

Suppose now that $p\mid n$, so $T=P\times Y$ with $P=\langle x\rangle$ of order $p$ and $|Y|=m=n/p$. On $E=G\times Y$ the rows $w_d$ for $d\mid m$ still fall under Lemma~\ref{lem:test}. We denote the target multiplicities by $a(S,\eta)$ and, assuming for now that they are nonnegative, the corresponding projective $RE$-lattice of character $\Theta|_E$ by $W$.

To recover the trace at $(s,yx^i)$ for $p\nmid i$, we separate the classes in $w_{p|y|}$ according to their $p$-parts. For each $G$-class of $p$-parts occurring in the rows $w_{pd}$, including the identity class, we fix a representative $h$. Its centralizer $C=C_G(h)$ carries the rows
\begin{equation}\label{eq:central}
           v^h_d(c)=w_{pd}(hc)\qquad(c\in C\text{ $p$-regular},\ d\mid m)
\end{equation}
extended by zero elsewhere. In fact the $C$-classes of $p$-regular elements correspond bijectively to $G$-classes with $p$-part conjugate to $h$, since any conjugator taking $hc$ to $hc'$ fixes $h$ by primary decomposition. In particular $C_C(c)=C_G(hc)$. On the support, $|c|\mid d$ and the $C$-class of $c$ is rational. For any coprime power of $c$ we can raise $hc$ to an exponent giving that power modulo $|c|$ and congruent to $1$ modulo $p$. Rationality in $G$ then provides the required conjugator in $C$.

For $r\mid d$ prime, the congruence in \eqref{eq:rows} survives restriction to this fibre since taking $r$th powers preserves the $p$-count. On the support, $h^r c^r$ and $hc^r$ are conjugate in $G$ by rationality, using an exponent congruent to $r$ modulo $p$ and to $1$ modulo $|c^r|$. Thus deletion on the labels induces precisely the power map on the $C$-classes. Lemma~\ref{lem:test} now gives a virtual projective $V_h=V_h^+-V_h^-$ over $R[C\times Y]$. The two terms correspond to the two signs of the multiplicities $b_h(U,\eta)$ for simple $\Bbbk C$-modules $U$. In particular,
\begin{equation}\label{eq:bh}
                      |b_h(U,\eta)|\le131\dim U
\end{equation}
by the row norms. For fixed $\eta$, over a splitting ring the two sign parts together are a summand of $131$ copies of the regular $C$-module. The cover of $U$ occurs $\dim U$ times in one regular module, and the two lists have disjoint support.

\subsection{Implementing the signs}

The augmentation ideal $I$ of $RP$ has trace $-1$ on every nonidentity element of $P$. Tensoring the negative part with $I$ therefore realizes its sign at precisely the coordinates still to be prescribed, at a cost of $p-1$ copies on restriction to $E$. To select the fibre over $h$ in the induced character, we let $x$ act on both $V_h^\pm$ as the central element $h^{-1}$ of $C$. With $I$ inflated from $P$, the resulting lattice is
\begin{equation}\label{eq:B}
 B=\bigoplus_h\Ind_{C_G(h)\times Y\times P}^{\Gamma}
          \bigl(V_h^+\oplus(V_h^-\otimes_R I)\bigr).
\end{equation}

\begin{lemma}\label{lem:trace}
The restriction of $B$ to $E$ is projective. Its character agrees with $\Theta$ at all $(s,yx^i)$ with $i\not\equiv0\pmod p$.
\end{lemma}
\begin{proof}
On restriction to $E$, each summand is induced from $C\times Y$ and the tensor factor simply contributes its rank. For the character at $(s,yx^i)$ a coset $gC$ must first satisfy $g^{-1}sg\in C$. The projective character on $C\times Y$ vanishes unless $g^{-1}sg\,h^{-i}$ is $p$-regular, or equivalently
\[
                          g^{-1}s_p g=h^i .
\]
Rationality gives at most one such $h$, and in case of a match there is just one coset since $C_G(h^i)=C$. For $g^{-1}sg=h^ic$ the trace $-1$ on $I$ restores the signed difference with value
\[
        |C_C(c)|w_{p|y|}(hc)=|C_G(s)|w_{p|y|}(s).
\]
Indeed $hc$ and $h^ic$ are coprime powers of one another and are conjugate if either belongs to the support. This argument covers zero entries as well. If no $h$ matches, both traces vanish.
\end{proof}

\subsection{Removing projective summands over the product}

The restriction of $B$ to $E$ can be much larger than $W$. We can discard a $\Gamma$-projective summand without disturbing any of the traces in Lemma~\ref{lem:trace}, since each element off $E$ is $p$-singular in $\Gamma$. The commuting action of $P$ on the $E$-top tells us exactly how many copies of each $E$-cover must remain.

For a $\Bbbk P$-module $M$ let $\nu(M)$ be the sum of the dimensions of the Jordan blocks of $x-1$ of size less than $p$. Blocks of size $p$ are free. For instance, blocks of lengths $p,p,r$ with $r<p$ contribute $2p+r$ to the original multiplicity but only $r$ to $\nu$. This quantity is additive on direct sums and satisfies $\nu(M^*)=\nu(M)$.

\begin{lemma}[Projective removal]\label{lem:remove}
Let $J$ be finite and let $D$ be an $R[J\times P]$-lattice projective over $RJ$. Split off a maximal projective $R[J\times P]$-summand, leaving $D_0$. For a simple $\Bbbk J$-module $S$ the multiplicity of its cover in $D_0|_J$ is
\begin{equation}\label{eq:remove}
              \nu\bigl(\Hom_{\Bbbk J}(\overline D,S)\bigr),
\end{equation}
where $P$ acts by precomposition with the inverse.
\end{lemma}

\begin{proof}
The $J$-top $D/\rad(RJ)D$ is a module over $A[P]$ for $A=RJ/\rad(RJ)$. Over $\Bbbk$ its multiplicity spaces are dual to the Hom spaces in \eqref{eq:remove}. The free blocks already split off on the top over the prime field, since in each matrix factor of $A$ the nilpotent operator $x-1$ has Jordan form over the corresponding finite field. A block of length $p$ thus gives a summand $U\otimes_{\F_p}\F_p P$ with $U$ a simple $A$-module.

The point is to lift this splitting without averaging over $P$. If $Q_U$ is the $RJ$-projective cover of $U$, then $D'=Q_U\otimes_R RP$ has the required $J$-top. Its projectivity over the product lifts the inclusion to a product map $i\colon D'\to D$. Projectivity of $D$ over $RJ$ lifts a left inverse on tops to an $RJ$-map $j\colon D\to D'$. Although this lift need only be $J$-linear, $ji$ is invertible by Nakayama's lemma and finite $R$-rank. Hence $i$ splits over $RJ$ and in particular over $R$. A projective group lattice is injective for $R$-split injections, since the regular lattice is coinduced from $R$ and the property passes to summands. Applied to $D'$, this gives the splitting over $R[J\times P]$.

Conversely, a projective product summand contributes only free blocks to the multiplicity spaces, as one sees on the regular product module. Repeating the splitting until none remains proves \eqref{eq:remove}.
\end{proof}

For $J=E$ and $D=B$, denote the remainder by $B_0$ and its $E$-cover multiplicities at $S\otimes\eta$ by $d(S,\eta)$. We must compare these residual multiplicities with $a(S,\eta)$. Each removed summand leaves the traces off $E$ unchanged and subtracts a multiple of $p$ from each $E$-multiplicity. For $h\ne1$ we measure the contribution of its fibre by $f_h(S)=\nu(S|_{\langle h\rangle})$, identifying $x$ with $h$.

\begin{proposition}\label{prop:cost}
For every $S,\eta$ we have
\begin{align}
 d(S,\eta)&\le(p-1)\left(|b_1(S,\eta)|+131\sum_{h\ne1} f_h(S)\right),\label{eq:cost}\\
 d(S,\eta)&\equiv a(S,\eta)\pmod p.\label{eq:refill}
\end{align}
For $S=\one$ one has $d(\one,\eta)=a(\one,\eta)$. If $a(S,\eta)\ge d(S,\eta)$ for all $S,\eta$, there exists an $R\Gamma$-lattice of character $\Theta$ free of rank one on $RG$.
\end{proposition}

\begin{proof}
For each summand in \eqref{eq:B}, before tensoring with $I$, Frobenius reciprocity on $E$ identifies the relevant Hom space with
\[
          \Hom_{\Bbbk C}\bigl((\overline{V_h^\pm})_\eta,S|_C\bigr).
\]
Precomposition with $x^{-1}$ acts by $h$ on $S$, since $x$ acts as $h^{-1}$ on the source. The two spaces together are a $P$-summand of $131$ copies of $S|_{\langle h\rangle}$ for $h\ne1$, by \eqref{eq:bh}. Indeed the splitting maps on the sources are $C$-linear and commute with $h$. This argument requires no semisimplicity of $S|_C$.

The negative part brings in the extra factor $\overline I^*$. Tensoring a free $\Bbbk P$-module diagonally with any module preserves freeness, as is seen by transporting a basis of the second factor along the regular basis of the first. Thus only the nonfree blocks contribute, and their total dimension grows by at most a factor $p-1$. At $h=1$ the dimension before tensoring is exactly $|b_1(S,\eta)|$, giving \eqref{eq:cost} after summation.

For $S=\one$, the marginal in \eqref{eq:rows} makes $b_h(\one,\eta)$ equal to one for count one and trivial $\eta$, and zero otherwise. The sole multiplicity space is a trivial line, just as required by the masses of $w_d$ in $a(\one,\eta)$.

The same augmentation ideal accounts for the congruence \eqref{eq:refill}. On restriction to $E$ it has rank $p-1\equiv-1\pmod p$, so the multiplicities in \eqref{eq:B} reduce modulo $p$ to those of the sum of the induced virtual differences. Pairing with the restricted Brauer character gives
\[
 d(S,\eta)\equiv\frac1m\sum_{y\in Y}\eta(y^{-1})
       \sum_h\sum_{[c]\text{ in }C_G(h)}
          w_{p|y|}(hc)\,\varphi_S(c^{-1})\pmod p,
\]
where the inner sum is over $p$-regular classes. On the support $c$ is conjugate to $(hc)^p=c^p$ by rationality of its $C_G(h)$-class. The two inner sums are thus the row pairing for $P_p w_{p|y|}$. Equation~\eqref{eq:rows} and $p\nmid m$ give the desired congruence, since the removed multiplicities are multiples of $p$.

If $d\le a$ entrywise, \eqref{eq:refill} makes $(a-d)/p$ a nonnegative Frobenius-invariant list. For the $RE$-projective $D$ with this list, the lattice
\[
                          B_0\oplus(D\otimes_R RP)
\]
restricts to $W$ on $E$. The added summand has zero trace off $E$, so the character is \eqref{eq:theta} everywhere and the restriction to $G$ is the regular projective $RG$.
\end{proof}

\section{Small traces and free summands in cross characteristic}\label{sec:cross}

A single estimate on weight spaces controls both sides of the comparison in Proposition~\ref{prop:cost}. On an orbit of weights moved by a regular element the trace vanishes. If the moving element has order equal to the coefficient characteristic, the spaces on the orbit form a free cyclic module. In either case we need only bound the total dimension on the fixed weights. Here $\delta=10^5/Q$, and in positive characteristic the character means the Brauer character, evaluated only on regular elements for that characteristic.

\begin{proposition}\label{prop:cross}
Let $S$ be a nontrivial simple $G$-module over an algebraically closed field of characteristic different from $Q$, allowing characteristic zero. Write $D=\dim S$.
\begin{enumerate}
\item At every nonidentity label in the rows or obtained by deletion, the character has absolute value at most $\delta D$ whenever defined.
\item In characteristic $p\mid n$, each nonidentity $p$-part $h$ of such a label satisfies $f_h(S)\le\delta D$.
\end{enumerate}
\end{proposition}

The zero weight is fixed in every such action. A uniform bound for its multiplicity follows by comparing the fixed spaces of neighbouring root subgroups.

\subsection{A bound from the root subgroups}

In a hyperbolic basis $e_i$, $i=\pm1,\ldots,\pm9$, opposite indices are paired by the symmetric form $(\, ,\, )$. For distinct nonopposite indices $i,j$ the root subgroup $X_{ij}$ consists of the transformations
\[
       v\longmapsto v+a\bigl((v,e_i)e_j-(v,e_j)e_i\bigr),
                         \qquad a\in\F_Q .
\]
Interchanging $i,j$ gives the same subgroup. These $144$ subgroups generate $\Omega$ by root subgroup generation for the split group \cite{Carter,Taylor}. They map injectively to $G$ and we use the same notation for their images.

We regard two pairs as adjacent if they share an index and the three indices have distinct absolute values. The graph is connected, since the pairs are edges of the complete multipartite graph with nine parts $\{i,-i\}$. Its line graph is connected, and a step with opposite unshared endpoints can be replaced by two steps through an unused absolute index.

For adjacent subgroups $X,X'$ the two nilpotent parts in the displayed formula have zero product in either order, so $XX'$ is an additive plane. The special linear group on the two unshared basis directions, acting contragrediently on their duals, lies in $\Omega$ by elementary generation. It fixes the shared direction and acts transitively on the nonzero dual vectors of this plane. Since $Q$ is prime, this gives transitivity on the nontrivial additive characters. On restricting $S$ to the plane all nontrivial weights thus have the same multiplicity. Of the $Q^2-1$ nontrivial weights, exactly $Q-1$ are trivial on $X$. Consequently
\[
          \dim S^X-\dim S^{XX'}\le D\,\frac{Q-1}{Q^2-1}
                                =\frac{D}{Q+1}.
\]
Along a spanning tree rooted at $X$ we intersect the fixed spaces in any order that places parents before children. The current intersection lies inside the parent's fixed space, so each child costs at most $D/(Q+1)$ dimensions. Since the final intersection is $S^G=0$, the $143$ edges give
\begin{equation}\label{eq:root}
                         \dim S^X\le\frac{143D}{Q+1}.
\end{equation}
This applies to the root direction of any independent orthogonal singular pair. Witt extension carries the pair to a basis pair, and a nondegenerate plane perpendicular to the target pair supplies the determinant and spinor corrections.

\subsection{The moving weight spaces}

The choice of an abelian $Q$-subgroup normalized by a representative $s$ depends on its blocks. A paired block lets us arrange that only the zero weight is fixed. For a pure $3$-label we shall also count fixed weights of nonzero norm and nonzero isotropic weights.

\begin{proof}[Proof of Proposition~\ref{prop:cross}]
Suppose first that the nonidentity label of $s$ has a $7$- or $11$-block. One of the two irreducible totally singular spaces $U$ in that block has dimension $3$ or $5$. The alternating maps $U^*\to U$, acting by upper unitriangular matrices on $U\oplus U^*$, give the additive group of $\bigwedge^2 U$, which contains a root subgroup. On $\bigwedge^2 U$ the eigenvalues of $s$ are pairwise products of eigenvalues on $U$. None equals one since the Frobenius orbit on $U$ is disjoint from its inverse. Thus only the zero additive character is fixed, and \eqref{eq:root} bounds its weight space.

For a pure $3$-label there are at most five planes of order three, so the fixed space has dimension at least eight. It contains a hyperbolic pair $e,f$ with $(e,f)=1$, leaving $V=\langle e,f\rangle^\perp$ of dimension $16$. The unipotent radical of the line stabilizer of $e$ is the additive group of $V$. Its element indexed by $v\in V$ fixes $e$ and acts by
\[
     w\longmapsto w-(w,v)e\quad(w\in V),\qquad
     f\longmapsto f+v-\tfrac12(v,v)e .
\]
These transformations compose by addition, have odd order and contain root subgroups. Conjugation by $s$ acts on the parameters as $s|_V$. The form identifies the additive characters with vectors of $V$, after fixing a nontrivial additive character of $\F_Q$.

Multiplicities are constant on each $\Omega(V)$-orbit. Witt extension and the two corrections on a perpendicular nondegenerate plane, available also for an isotropic target, give transitivity on nonzero vectors of each norm. Every such orbit has at least $(Q-1)Q^{14}$ vectors. Indeed, in a hyperbolic pair of coordinates any nonzero first entry and any choice of the other fourteen coordinates determine the second entry uniquely from the norm. Since the fixed space of $s$ on $V$ has dimension at most $14$, the fixed proportion in each nonzero orbit is at most $1/(Q-1)$. Including the zero weight, the total dimension on fixed weights in either construction is bounded by
\[
                    D\left(\frac{143}{Q+1}+\frac1{Q-1}\right)<\delta D .
\]

On a moved orbit of length $l>1$ for a regular $s$, an eigenbasis of $s^l$ on one weight space gives strings whose eigenvalues are all $l$th roots of the return eigenvalue. Their ordinary lifts sum to zero. In characteristic $p$, if $s$ has order $p$, transporting a basis around a moved orbit instead gives a free module, since the orbit has length $p$. The primary labels in the second assertion are themselves obtained by deletion, so the fixed-weight bound applies in both cases.
\end{proof}

\subsection{The local and ordinary consequences}

In positive characteristic the estimates leave room for all the multiplicities remaining after projective removal. In characteristic zero they ensure that the $T$-fixed space contains every irreducible $G$-module, a fact we shall need for integral descent.

\begin{corollary}\label{cor:cross}
For every $p\ne Q$ there is a $\Z_p\Gamma$-lattice of character $\Theta$ free of rank one over $\Z_pG$. Moreover,
\[
                      \langle\Theta,\chi\otimes\one_T\rangle_\Gamma>0
                 \qquad(\chi\in\operatorname{Irr}_{\C}(G)).
\]
\end{corollary}
\begin{proof}
For $p\nmid n$ the identity term in \eqref{eq:test} contributes $D/n$. Each other row avoids the identity of $G$ and has norm at most $131$. Thus for $S$ nontrivial the coefficient is at least $D(1/n-131\delta)>0$. For $S$ trivial the row sums give precisely the trivial character of $T$.

For $p\mid n$ the same argument on $Y$ gives $a(S,\eta)\ge D(1/m-131\delta)$ for nontrivial $S$. At $h=1$ in \eqref{eq:central}, even the row for $y=1$ avoids the identity, so $|b_1(S,\eta)|\le131\delta D$. Since each prime has at most five nonzero block counts, \eqref{eq:cost} now gives
\[
        d(S,\eta)\le 6\cdot131(p-1)\delta D
                     <D(1/m-131\delta)\le a(S,\eta).
\]
For the trivial simple we have equality by Proposition~\ref{prop:cost}, completing the local construction. In characteristic zero the same trace estimate gives the lower bound $\chi(1)(1/n-131\delta)$ for nontrivial $\chi$, and the pairing is one for the trivial character.
\end{proof}

\section{Simple modules in defining characteristic}\label{sec:def}

In characteristic $Q$ even the exterior square has trace $105$ at the label $\lab{100}$ in dimension $153$. The small-trace argument of Section~\ref{sec:cross} can no longer prove nonnegativity in \eqref{eq:test}. Two features of the highest weight now matter. Its class modulo the root lattice determines whether the representation descends to $G$, and its position relative to the bottom alcove determines which character estimate we can use.

\subsection{The root lattice and the bottom alcove}

By Steinberg's restriction theorem \cite[Theorem~2.3]{Luebeck}, the inflation of a simple module $S$ to $\Spin^+_{18}(Q)$ is the restriction of a simple rational module $L(\lambda)$ for the split simply connected algebraic group of type $D_9$, with $0\le\pair{\lambda}{\alpha_i^\vee}<Q$ at every simple root. The entire algebraic center of order four is rational and acts trivially, so $\lambda$ lies in the root lattice. In orthonormal coordinates this means
\[
       \lambda_1\ge\cdots\ge\lambda_8\ge|\lambda_9|,\qquad
       \lambda\in\Z^9,\qquad \sum_i\lambda_i\equiv0\pmod2 .
\]
The roots are $\pm e_i\pm e_j$ for $i<j$, with the positive roots $e_i\pm e_j$. They coincide with their coroots. We use
\[
       \rho=(8,7,6,5,4,3,2,1,0),\qquad \theta=(1,1,0,\ldots,0)
\]
for the half sum of the positive roots and the highest root.

The distinction between the covering group and $G$ matters even for our choice of rows. In Section~\ref{sec:rows} the exterior square ruled out $\widetilde w_{231}$ and the fourth exterior power ruled out $\widehat w_{231}$. The fifth would rule out even the rows of Table~\ref{tab:rows} if it descended to $G$. On the odd lift of $(a,b,c)$ its trace is the coefficient of $Z^5$ in $\prod_i(1+\xi_i Z)$, namely $\binom{x}{5}+a\binom{x}{2}$ for $x=18-3a-7b-11c$. In increasing order of the divisors of $231$ the row traces are
\[
                 (8568,3108,462,21,273,6,0,174).
\]
For a character of $T$ of order three, \eqref{eq:test} would give $-3696/231=-16$. Since $-I$ acts as $-1$, the fifth exterior power supplies no test on $G$.

A $Q$-restricted simple $L(\lambda)$ remains simple on the first Frobenius kernel of the simply connected algebraic group \cite[p.~1 of the preprint]{Gruber}. The distribution algebra of this kernel is the restricted enveloping algebra of its Lie algebra \cite[I.8.4, I.8.6, I.9.6 and II.3.3]{Jantzen}, see also \cite[Definition~2.3 and the paragraph following it]{Gruber}. Thus $L(\lambda)$ is simple also as a module for the Lie algebra. If $\pair{\lambda+\rho}{\theta}<Q$, the weight is in the open bottom alcove and the linkage principle gives simplicity of the Weyl module \cite[\S1.2, equations (3)--(4) and the preceding discussion]{McNinch}. Its formal character is given by the Weyl formula, and evaluation at ordinary lifts of the torus eigenvalues gives the Brauer character. Section~\ref{sec:weyl} treats this case.

\subsection{Weights near zero modulo the field prime}

Along a long root string the eigenvalues cancel in complete periods whenever the root is nontrivial on the element in question. On a short string the weights pair near zero with that root modulo $Q$. We show that substantial concentration at one root would force simultaneous concentration at all roots, and then use the size of the highest weight to rule this out.

\begin{proposition}\label{prop:large}
If $\pair{\lambda+\rho}{\theta}\ge Q$, then at every nonidentity label $s$ one has $|\varphi_S(s)|<10^{-6}\dim S$. All coefficients in \eqref{eq:test} are then positive.
\end{proposition}

We give a torus weight $\mu$ of $L(\lambda)$ probability $\dim L(\lambda)_\mu/D$, where $D=\dim L(\lambda)$, and denote the distance from $u\in\Z$ to $Q\Z$ by $|u|_Q$. Starting with a bound $H$ on one pairing, we allow $J$ at neighbouring roots and $K$ at all roots. We shall use $M$ shifts to bound the mass satisfying all these restrictions. The values we need are
\[
               H=10^{10},\quad J=10^{23},\quad K=10^{36},\quad M=10^{52}.
\]

\begin{lemma}\label{lem:strings}
For roots $\alpha,\beta$ with $|\pair{\alpha}{\beta}|=1$ and positive integers $L,N<Q/2$,
\begin{equation}\label{eq:strings}
 \Pr\bigl(|\pair{\mu}{\alpha}|_Q\le L,\ |\pair{\mu}{\beta}|_Q>N\bigr)
                  \le\frac{2L+1}{N}.
\end{equation}
\end{lemma}
\begin{proof}
The $\beta$-strings are visible on restriction to the rank-one subgroup $\SL_2$ for $\beta$ together with the connected centralizing subtorus of the maximal torus. Their tori cover the full torus by an isogeny, and passage to composition factors preserves weight multiplicities. Each factor is the tensor product of a simple $\SL_2$-module and a character of the central torus. By the tensor product theorem \cite[Theorem~2.2]{Luebeck} for $\SL_2$, the lowest base-$Q$ digit $a$ of its highest weight contributes the symmetric power of degree $a<Q$. The higher digits shift the root steps by multiples of $Q$. For fixed weights in those digits the resulting string has consecutive steps $\beta$ indexed by $0\le i\le a$, with $\beta$-pairings congruent to $-a,-a+2,\ldots,a$ modulo $Q$.

A string meeting the event in \eqref{eq:strings} must have $a>N$. Its $\alpha$-pairings change by $\pm1$, so they are distinct modulo $Q$ and at most $2L+1$ of the $a+1$ places qualify. The same proportion bound holds on summing over the strings.
\end{proof}

Let $\mathcal B$ denote the event $|\pair{\mu}{\beta}|_Q\le K$ for all roots $\beta$. Up to sign any two roots are at distance at most two in the graph with adjacency $|\pair{\alpha}{\beta}|=1$. For disjoint index pairs an intermediate root uses one index from each, and for orthogonal roots on the same pair it uses one of their indices and a new one. If the pairing at $\alpha$ is within $H$ of $Q\Z$ but the pairing at the other end of such a path is more than $K$ away, one of the steps must violate the successive bounds $H,J,K$. The probabilities of these two events are bounded by \eqref{eq:strings} with $(L,N)=(H,J)$ and $(J,K)$. The union bound gives
\begin{equation}\label{eq:union}
 \Pr\bigl(|\pair{\mu}{\alpha}|_Q\le H\bigr)
 \le \Pr(\mathcal B)+144\left(\frac{2H+1}{J}+\frac{2J+1}{K}\right).
\end{equation}

\begin{lemma}\label{lem:inject}
Under the hypothesis of Proposition~\ref{prop:large},
\begin{equation}\label{eq:mass}
                          \Pr(\mathcal B)\le\frac{144(2K+1)}{M}.
\end{equation}
\end{lemma}
\begin{proof}
A weight in $\mathcal B$ can be shifted in many ways, but only a few of these shifts can end at any given weight. To make this dimension count precise, let $E_\beta$ be a nonzero root vector for each of the $144$ roots. We use ordinary powers in the restricted enveloping algebra. For every $1\le j\le M$ the map
\[
 L(\lambda)_\mu\longrightarrow\bigoplus_\beta L(\lambda)_{\mu+j\beta},
                   \qquad v\longmapsto(E_\beta^j v)_\beta
\]
is injective. Indeed, if every $E_\beta^j$ killed the same nonzero $v$ in this weight space, the Lie submodule generated by $v$ would be spanned by ordered root monomials with each exponent below $j$, applied to $v$. To see this, one can commute toral factors to the right, where they act by scalars, and order the root factors. Whenever a word contains $j$ copies of one root vector, commuting those copies to the far right gives a main term killing $v$. All commutators shorten the word, so induction on its length gives the claimed spanning set.

Each root operator shifts the actual algebraic torus weight by its root. Since $\max_\beta|\pair{\rho}{\beta}|=15$, this would confine the $\rho$-pairings of the span to an interval of radius $144\cdot15(j-1)$ about $\pair{\mu}{\rho}$. But simplicity for the restricted enveloping algebra forces the span to contain both the highest weight and its longest Weyl group translate. Their pairings with $\rho$ are opposite, and
\[
          \pair{\lambda}{\rho}\ge\lambda_1+\lambda_2\ge Q-15
                                 >144\cdot15M.
\]
Thus the interval cannot contain both, proving injectivity.

Summing the dimension inequalities over $\mu$ in $\mathcal B$ and $1\le j\le M$ gives $MD\Pr(\mathcal B)$ on the left. For a given output weight $\gamma$ and root $\beta$, the source must be $\gamma-j\beta$, so $|\pair{\gamma}{\beta}-2j|_Q\le K$. Since $2M<Q$, the residues are distinct and at most $2K+1$ values of $j$ contribute. The right side is therefore at most $144(2K+1)D$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:large}]
The odd-order lift of $s$ to the simply connected group is noncentral, so in a maximal torus containing it some root $\alpha$ has $\alpha(s)\ne1$. Every weight on an $\alpha$-string with $a\le H$ satisfies $|\pair{\mu}{\alpha}|_Q\le H$, and \eqref{eq:union} and \eqref{eq:mass} bound their total relative multiplicity. On a longer string the lifted eigenvalues form a geometric progression with nontrivial ratio of order dividing $231$. Complete periods sum to zero, leaving absolute value at most $231$ on each of at most $D/H$ long strings. Hence
\[
 \frac{|\varphi_S(s)|}{D}\le\frac{231}{H}
       +144\left(\frac{2H+1}{J}+\frac{2J+1}{K}+\frac{2K+1}{M}\right)
       <10^{-6}.
\]
The coefficient at any $\eta$ is at least $D(1/231-131\cdot10^{-6})>0$ by \eqref{eq:test}.
\end{proof}

\section{Weyl characters on the selected classes}\label{sec:weyl}

For the weights in the bottom alcove we can use the Weyl character formula. It is convenient to prove the required inequalities for all dominant weights in the root lattice. With all but the first part fixed, only one row of the Weyl determinant varies, and the dimension grows faster than the traces at our nonidentity labels. After bounding the contribution of large gaps in the tail of the weight, we can add the traces with their signs along each remaining ray before estimating their polynomial coefficients. The same argument will apply in Section~\ref{sec:minus-weyl}.

For a dominant weight $\lambda\in\Z^d$ in orthogonal coordinates, let $\ell=(\lambda_1,\ldots,\lambda_{d-1},|\lambda_d|)$ and $b=\ell+\rho$, where we use the notation
\[
 \rk{r}=(r-1,\ldots,0),\quad \rho=\rk{d},\quad
 V(x)=\prod_{i<j}(x_i-x_j),\quad D(x)=\prod_{i<j}(x_i^2-x_j^2).
\]
The Weyl dimension is $\Delta=D(b)/D(\rho)$. The character value $F_t=F_t(b)$ at a label $t$ contributes to the trace $T_m=\sum_t w_m(t)F_t$ at order $m$, with $T_1=F_0=\Delta$. For $n=231$, $d=9$ we require even $|\ell|$. A cyclic character is described for our purposes by $A_p\in\{0,1\}$, equal to one when its restriction to the subgroup of order $p$ is nontrivial. Its Fourier numerator is given by
\begin{equation}\label{eq:N}
 R_m(A)=\prod_{p\mid m}(p-1-pA_p),\qquad N_A=\sum_{m\mid n}R_m(A)T_m .
\end{equation}
The factors $R_m(A)$ are the character sums over elements of order $m$ used in Lemma~\ref{lem:test}. Since the classes are stable under inversion, $N_A/231$ is precisely the coefficient in \eqref{eq:test} for a weight in the bottom alcove.

\begin{proposition}\label{prop:weyl}
For every dominant root-lattice weight of type $D_9$ and every $A\in\{0,1\}^3$ one has $N_A\ge0$. For $|\ell|>2$ the sharp lower bound for $N_A/\Delta$ is $211/1235$, with equality precisely at $(3,3,2)$ for characters of order three.
\end{proposition}

\subsection{Two determinant formulas}

Repeated eigenvalues make the usual quotient of alternants indeterminate. Both determinants contain the same evaluation factor, which we can cancel before the arguments coalesce. For the lifted eigenvalue pairs let $y_j=z_j+z_j^{-1}$. The polynomials $\mathcal C_0=2$, $\mathcal C_1=X$, $\mathcal C_{a+1}=X\mathcal C_a-\mathcal C_{a-1}$ satisfy $\mathcal C_a(z+z^{-1})=z^a+z^{-a}$. Since each label has $e\ge1$ fixed pairs, the character is
\begin{equation}\label{eq:det}
                 F_t=\det(\mathcal C_{b_i}(y_j))/\det(\mathcal C_{\rho_i}(y_j)).
\end{equation}
Indeed summing over even sign choices in type $D$ gives half the sum of the two determinants with entries $z_j^{b_i}\pm z_j^{-b_i}$. The minus determinant vanishes for $\rho_d=0$. In the numerator it contains $\prod_j(z_j-z_j^{-1})$ times a polynomial alternant in the $y_j$. After cancellation of the Vandermonde the fixed pair still kills this term, for either sign of $\lambda_d$.

For $q=p$ or $p^2$ dividing $n$, with $p$ prime, let $k_q$ count blocks containing all primitive $q$th roots once. In each factor indexed by $q$, the letter $p$ denotes its underlying prime. The monic polynomial having the $y_j$ as roots with multiplicity is
\[
 f_t=(X-2)^e\prod_q f_q^{k_q},\qquad
 f_q=1+\sum_{i=1}^{(p-1)/2}\mathcal C_{iq/p}.
\]
Indeed $z^{\phi(q)/2} f_q(z+z^{-1})=\Phi_q(z)$, the cyclotomic polynomial. In particular $f_3=X+1$, $f_7=X^3+X^2-2X-1$ and $f_{11}=X^5+X^4-4X^3-3X^2+3X+1$.

For distinct roots, each evaluation matrix in \eqref{eq:det} factors as the matrix of row remainders modulo $f_t$ in the basis $\mathcal C_{d-1},\ldots,\mathcal C_1,1$, times the common matrix evaluating this basis. Once the common factor cancels, the denominator is $2$ (also in ascending monomials in rank nine since $\binom{9}{2}$ is even). As division by a monic polynomial gives remainders polynomial in its coefficients, this expression extends to repeated roots. Replacing the degree-zero row $\mathcal C_0$ by $1$ after reduction makes every row of degree below $d$ a coordinate vector. The modified numerator then equals $F_t$ if $b_d=0$ and $2F_t$ otherwise.

For an independent check let $h_i=0$ for $i<0$ and
\[
 H(X)=\sum_{i\ge0}h_iX^i=(1-X)^{-2e}\prod_q
                 \left(\frac{1-X^{q/p}}{1-X^q}\right)^{k_q}.
\]
These are the complete symmetric functions of the natural eigenvalues. For $r$ nonzero parts the orthogonal Jacobi--Trudi formula for the modified numerator is
$\det(h_{\ell_i-i+j}-h_{\ell_i-i-j})_{i,j\le r}$.
Extending by the unit triangular tail gives a $d\times d$ determinant whose column $j$ consists of the coefficients at indices $b_i$ of $X^{d-j}(1-X^{2j})H(X)$. For generic pairs this rational function changes sign under $X\mapsto X^{-1}$ and has simple poles. Pairing reciprocal poles therefore writes it as a linear combination of
\[
 (1-zX)^{-1}+(1-z^{-1}X)^{-1}-1.
\]
Inversion makes the two partial fraction coefficients equal. After subtracting the corresponding combinations of these series, the remainder has no poles and is bounded at infinity. It is therefore constant, and the change of sign under inversion makes it zero. The displayed series has coefficients $1,\mathcal C_1(y),\mathcal C_2(y),\ldots$. The change of columns cancels against the determinant at $\rho$, which is one in the extended formula. Continuity gives the assertion at the selected pairs as well.

\subsection{A bound in the last \texorpdfstring{$d-1$}{d-1} gaps}

We first seek a bound uniform in the first part, strong enough to leave only finitely many tails $(\ell_2,\ldots,\ell_d)$ for separate treatment. We group the nonzero angles up to sign into labelled blocks of sizes $h_1,\ldots,h_s$, allowing equal sizes. A zero angle absorbs any sign parity. The roots taking value one on a representative $g$ form $\Phi_0=D_e\times\prod_j A_{h_j-1}$, with singleton factors empty. The other roots contribute $B_t=\prod_{\alpha>0,\ \alpha(g)\ne1}|1-\alpha(g)|$ to the denominator. With $l_p=(p-1)/2$ we can compute this factor from the block multiplicities alone, obtaining
\begin{equation}\label{eq:B2}
 B_t^2=\prod_p p^{2e k_p+\binom{k_p}{2}+(l_p-1)k_p^2}
        \prod_{p:\ k_{p^2}=1}p^{2e+\delta_{p^2}},\qquad
        (\delta_9,\delta_{25})=(4,17).
\end{equation}
Each fixed pair gives $\prod_{\{z,z^{-1}\}}|1-z|^2=f_q(2)=p$ per block before squaring. Within one nonzero angle only sums contribute, and squaring permutes the inverse pairs. Between distinct angles the two factors multiply to $|y_i-y_j|$. The absolute discriminants of $f_p,f_9,f_{25}$ are $p^{l_p-1},3^4,5^{17}$ respectively, and the absolute resultants for distinct underlying primes are one, by Sylvester determinants. Each block of order $p^2$ occurs at most once and never with a block of order $p$. Missing counts are zero.

The numerator has cancellations from the same subsystem $\Phi_0$. To retain them we sum over ordered partitions of the indices into $I_0,\ldots,I_s$ of sizes $e,h_1,\ldots,h_s$. Subtuples are read in decreasing order, and $L(x)=\sum_{\sigma_i=\pm1}|V((\sigma_i x_i)_i)|$ accounts for all choices of signs on one moving block.
\begin{lemma}\label{lem:major}
For $t\ne0$,
\begin{equation}\label{eq:U}
 \frac{|F_t|}{\Delta}\le U_t(b)=
 \frac{D(\rho)\sum_{(I_0,\ldots,I_s)}D(b_{I_0})\prod_j L(b_{I_j})}
 {D(b)D(\rk{e})\lfloor B_t\rfloor\prod_j V(\rk{h_j})},
\end{equation}
where products over $j$ run from $1$ to $s$.
\end{lemma}
\begin{proof}
As $g\exp(uH)$ approaches $g$ for generic $H$, cancellation in the Weyl numerator takes place within the right cosets $W_0w$ of the subsystem group. The phase is constant there since subsystem reflections change weights by multiples of roots taking value one. Up to sign and phase the sum on one coset is
$\sum_{v\in W_0}\det(v)\exp(u\pair{v w(b)}{H})$.
The coefficient of $u^k$ is homogeneous of degree $k$ in each of $w(b)$ and $H$ and alternates in both arguments. It is thus divisible in each by the product of the positive subsystem root forms. All terms with $k<|\Phi_0^+|$ vanish, and at equality only a constant remains after division. Substituting the subsystem half sum $\rho_0$ for $w(b)$ determines this constant by the denominator formula. Dividing by the vanishing denominator factors leaves in modulus
\[
 \prod_{\alpha\in\Phi_0^+}\frac{|\pair{w(b)}{\alpha}|}{\pair{\rho_0}{\alpha}} .
\]
This gives $D(b_{I_0})/D(\rk{e})$ and the signed absolute Vandermondes divided by $V(\rk{h_j})$, since the type $A$ half sum differs by a constant vector. The cosets specify the index sets and all signs on nonzero angles. Only sign parity matters on $I_0$ and is forced, even for $e=1$, giving $2^{d-e}d!/(e!\prod_j h_j!)$ cosets. The remaining factors have product of moduli $B_t$. Taking absolute values and using the integer square root in \eqref{eq:B2} proves the bound.
\end{proof}

The sum in Lemma~\ref{lem:major} factors recursively. Each choice of $I_1,\ldots,I_s$ contributes its $L$ factors multiplied by $D$ on the leftover tuple. When only $k$ singleton blocks remain, the sum of $D$ over the remaining $e$-subsets has the common multiplier $2^k k!$ from signs and assignments. For $h$ entries,
\[
 L(x)=2^hD(x_{\rm odd})D(x_{\rm even})\prod_{\substack{1\le i\le h\\ h-i\ \mathrm{odd}}}x_i .
\]
Indeed the sign of a signed difference for $i<j$ is $\sigma_i$. Multiplying by $\prod_i\sigma_i^{h-i}$ and summing selects the matching parity of powers in each row of the Vandermonde. Separating parities gives the formula with positions starting at one, also at ties by continuity.

In the gaps $x_i=\ell_i-\ell_{i+1}$, with $\ell_{d+1}=0$, we have $b_i=d-i+\sum_{j\ge i}x_j$. In each summand of \eqref{eq:U}, before summing over signs, a numerator difference cancels one factor $b_i\pm b_j$ of $D(b)$, and a pair in $I_0$ cancels both. The remaining factors in the denominator are positive affine functions of the nonnegative real gaps, with nonnegative slopes. Their reciprocal product is therefore nonincreasing and log-convex. To account at once for all occurrences of a label in the rows, we weight it by its total absolute contribution over the cycle. For a set $\mathcal S$ of nonidentity labels this gives
\[
 H_t=\sum_{m\mid n}\phi(m)|w_m(t)|,\qquad U_{\mathcal S}=\sum_{t\in\mathcal S}H_tU_t .
\]
Convexity and monotonicity of $U_{\mathcal S}$ now reduce the estimate outside a simplex to its vertices. Indeed, suppose $\xi=\sum_{i=2}^d x_i/c_i\ge1$ for positive caps $(c_2,\ldots,c_d)$. Setting $x_1$ to zero and dividing the other gaps by $\xi$ can only increase the bound. The resulting vector is a convex combination of $c_i e_i$ with weights $x_i/(\xi c_i)$, so
\begin{equation}\label{eq:lower}
 \sum_{t\in\mathcal S} H_t|F_t|/\Delta\le U_{\mathcal S}(x)
                       \le\max_{2\le i\le d} U_{\mathcal S}(c_i e_i).
\end{equation}
Only the tails $(\ell_2,\ldots,\ell_d)$ inside $\xi<1$ remain. For a common denominator $M$ with each $M/c_i$ integral, the strict inequality is equivalent to $\sum_{i=2}^d (M/c_i)x_i<M$. If $B$ is the remaining right side after $x_d,\ldots,x_{i+1}$ have been fixed, the possible gaps are precisely $0\le x_i\le\lfloor(B-1)/(M/c_i)\rfloor$. This enumerates the tails from $i=d$ down to $2$, with initial value $B=M$ and new value $B-(M/c_i)x_i$ after each choice.

\subsection{Signed traces along a ray}\label{sec:rays}

With the tail fixed, only $s=b_1\ge b_2+1$ varies. To include cyclic groups of nonsquarefree order in the same argument, we index a character by the gcd $j$ of its exponent with $n$. Thus its \emph{order} is $n/j$, with $j=n$ for the trivial character. The sum of any one such character over elements of order $m$ is the Ramanujan sum $c_m(j)$. These sums multiply over the prime powers exactly dividing $m$. For $q$ a power of $p$, subtracting the sum over roots of order dividing $q/p$ from that over all $q$th roots gives
\[
 c_q(j)=q\mathbf1_{q\mid j}-(q/p)\mathbf1_{q/p\mid j}.
\]
The numerator $N_j=\sum_{m\mid n}c_m(j)T_m$ therefore agrees for squarefree $n$ with \eqref{eq:N} for $A_p=\mathbf1_{p\nmid j}$. A lower bound on $N_j$ benefits from the asymmetry between positive and negative Ramanujan sums. For $m>1$ let
\[
 u_m=\phi(m),\qquad v_m=\frac{u_m}{(\min_{p\mid m}p)-1},\qquad
 L_m(a,b)=\max\{-u_m a,v_m b\}.
\]
Whenever $c_m(j)$ is negative, at least one prime-power factor has modulus $\phi(q)/(p-1)$ instead of $\phi(q)$. Thus $-v_m\le c_m(j)\le u_m$, giving $c_m(j)z\ge-L_m(a,b)$ for every $z$ in the interval $[a,b]$. In particular
\begin{equation}\label{eq:absbound}
 \Delta-N_j\le\sum_{m>1} L_m(T_m,T_m)\le\sum_{t\ne0} H_t|F_t|.
\end{equation}

The last inequality can lose even the cancellation forced by restriction. On the exterior square of Section~\ref{sec:rows}, the rows in Table~\ref{tab:rows} give
\[
           \sum_t |w_{231}(t)F_t|=1398,\qquad
           T_{231}=\sum_t w_{231}(t)F_t=6.
\]
Since $T_{231}$ has coefficient $-60$ in $231m_3$, lowering the full trace by $231$ raises the multiplicity of each character of order three from $-60$ to zero. To retain cancellation along a whole ray we combine the coefficients of the traces before estimating them, using the unique expansion
\begin{equation}\label{eq:periods}
 F_t(s)=\sum_{i=0}^{2e-2} a_i s^i+
  \sum_{q:\ k_q>0}\sum_{i=0}^{k_q-1} s^i a_{qi}(s\bmod q),
 \qquad \sum_{r\equiv h\bmod q/p} a_{qi}(r)=0
\end{equation}
for every $h\bmod(q/p)$, with $r$ ranging over residues modulo $q$. Here and below the determinant defines the function even at auxiliary indices $s\ge1$ below $b_2+1$.

To see why this expansion holds, consider the first row in \eqref{eq:det}. Evaluating remainders is equivalent to taking derivatives of orders below the root multiplicities, by polynomial interpolation. At $2$ the derivative of order $i$ of $\mathcal C_s$ is polynomial in $s$ of degree $2i$, by expanding $2\cosh(su)$ in $2\cosh u-2$. At a nonfixed pair the change $y=z+z^{-1}$ is locally invertible. Differentiation gives combinations of $z^{\pm s}$ times polynomials in $s$ of degree at most $i$. The fibre condition in \eqref{eq:periods} singles out exactly the primitive $q$th frequencies. On a mode $z^s$ with $z^q=1$, the sum over one fibre is geometric of length $p$ and ratio $z^{q/p}$. It vanishes precisely when $z$ has order $q$. With $E$ the forward shift, these sequences satisfy the recurrence
\[
 (E-1)^{2e-1}\bigl(\prod_q\Phi_q(E)^{k_q}\bigr)F_t=0
\]
of order $2e-1+\sum_q k_q\phi(q)=2d-1$. The modes $s^i z^s$ lie in distinct generalized eigenspaces of $E$ for distinct $z$, and are independent for fixed $z$ by polynomial independence. Since the recurrence has nonzero constant and leading coefficients, any $2d-1$ consecutive values determine the sequence in both directions. Eliminating one residue per fibre therefore gives a nonsingular rational system using $s=1,\ldots,2d-1$. We interpolate each coordinate of the first row only once, since the tail enters through its cofactors alone.

For a signed combination $F$ we first add like terms in \eqref{eq:periods}. Taking the minimum and maximum of each resulting periodic coefficient over the residues gives bounding polynomials $F^-,F^+$. With $[P]_{a,i}=[Y^i]P(a+Y)$, a sufficient condition for $N_j>\gamma\Delta$ simultaneously for all $j$ and all integers $s\ge a\ge b_2+1$ is
\begin{equation}\label{eq:ray}
 \sum_{m>1}L_m\big([T_m^-]_{a,i},[T_m^+]_{a,i}\big)
       < (1-\gamma)[\Delta]_{a,i}\qquad(0\le i\le 2d-2).
\end{equation}
Indeed, for a given integer $s$ the residues determine a polynomial with coefficients between those of $T_m^-$ and $T_m^+$. The binomial shift preserves this order since $a\ge0$, and the interval inequality thus applies coefficient by coefficient before summation against $(s-a)^i\ge0$. The identity polynomial is a positive constant times $\prod_{i=2}^d(s^2-b_i^2)$, so all its shifted coefficients are positive. The common factor of two at full length cancels throughout.

We call the least integer $a\ge b_2+1$ satisfying \eqref{eq:ray} the cutoff. At an admissible index below it, the middle expression in \eqref{eq:absbound} may already be less than $(1-\gamma)\Delta$. If this estimate falls short, the formula for $v_m$ suggests retaining the exact $3$-part of the character, since $3$ gives the largest relative negative factor. For $\nu$ the largest power of $3$ dividing $n$ and $h\mid\nu$, let
\[
 S_r(h)=\sum_{a\mid \nu}c_a(h)T_{ar}\quad(r\mid n/\nu).
\]
For $h=\gcd(j,\nu)$ we have $N_j=\sum_{r\mid n/\nu}c_r(j)S_r(h)$, hence
\begin{equation}\label{eq:condition}
 N_j\ge S_1(h)-\sum_{r>1}L_r(S_r(h),S_r(h)).
\end{equation}
Only if this fails to exceed $\gamma\Delta$ for some $h$ do we form all $N_j$.

\begin{proof}[Proof of Proposition~\ref{prop:weyl}]
For the full set of nonidentity labels, the caps $(19,9,6,4,3,3,3,3)$ in \eqref{eq:lower} suffice. The floors of $10^6$ times the eight endpoint sums are
\[
 809374,\ 800900,\ 526677,\ 508488,\ 494851,\ 209413,\ 275508,\ 534327 .
\]
All eight sums lie below $1-211/1235$. The strict inequality for the remaining gaps leaves $1233$ rays. The largest value of $a-b_2-1$ at the first successful cutoff in \eqref{eq:ray} is $16$. Restricting the individual tests to even size leaves $69$ weights below the cutoffs, of which $62$ require \eqref{eq:condition} and only ten require all eight numerators. For the three of size at most two we give the multiplicity per character, indexed by order.
\[
\begin{array}{c|r|rrrrrrrr}
 \ell &\Delta&1&3&7&11&21&33&77&231\\\hline
 0&1&1&0&0&0&0&0&0&0\\
 (1,1)&153&9&0&2&4&1&1&1&0\\
 (2)&170&8&1&3&5&1&1&1&0
\end{array}
\]
For the others direct substitution of \eqref{eq:det} in \eqref{eq:N} gives
\[
\begin{array}{c|rrrrrrr}
 \ell&(3,1)&(2,2)&(2,1^2)&(1^4)&(3,3,2)&(1^8)&(2,1^8)\\\hline
 \min_j N_j/231&24&15&21&5&7596&62&837
\end{array}
\]
Comparison with $D(b)/D(\rho)$ gives equality in the claimed bound only at the indicated character order, with $\Delta=10\,270\,260$. All finite steps here and in Section~\ref{sec:minus-weyl} use the recursions above with exact arithmetic in \texttt{verify.py}.
\end{proof}

In all three problems $N_j/n$ is integral for every weight under consideration and
$\sum_{j\mid n}\phi(n/j)N_j=n\Delta$. Indeed each graph of domain order $a$ in Proposition~\ref{prop:rational} or Section~\ref{sec:graphs} contributes the induction to $T$ of the Weyl representation restricted to the cyclic action of its lifted eigenvalue pairs. Its trace at order $m\mid a$ is $n/a$ times the trace at the corresponding power, and zero otherwise. Rationality of the labels removes the choice of generator. Thus the signed sum is a virtual cyclic character of degree $T_1$, with multiplicity $N_j/n$ repeated $\phi(n/j)$ times for order $n/j$. This uses only the graph identities, independent of positivity.

\begin{corollary}\label{cor:local}
For every prime $p$ there is a $\Z_p\Gamma$-lattice of character $\Theta$ whose restriction to $G$ is free of rank one over $\Z_pG$.
\end{corollary}
\begin{proof}
Corollary~\ref{cor:cross} treats $p\ne Q$. At $Q$, Propositions~\ref{prop:large} and~\ref{prop:weyl} give nonnegativity for all simple modules. Lemma~\ref{lem:test} supplies the projective lattice and its regular restriction.
\end{proof}

\section{From the local lattices to an integral unit}\label{sec:global}

The local lattices have the same ordinary character $\Theta$. To place them in one rational module we must rule out a Schur-index obstruction, which rationality of the character values alone would leave open. Even then, a lattice locally free over the group ring may represent a nontrivial locally free class. Graph permutation characters resolve the first difficulty, and the action on the fixed space of $T$ resolves the second.

\subsection{Rational realization}

A homomorphism from a subgroup of $T$ to $G$ gives a rational permutation character supported over that subgroup. The index of the subgroup in $T$ multiplies each nonzero entry of the corresponding rows. The power congruences supply exactly this divisibility.

\begin{proposition}\label{prop:rational}
There is a $\Q\Gamma$-module $V$ of character $\Theta$. Its restriction to $G$ is isomorphic to $\Q G$, and its scalar extension to $\Q_p$ is the span of the lattice of Corollary~\ref{cor:local} for every $p$.
\end{proposition}

\begin{proof}
For $d\mid n$ let $T_d=\langle\tau^{n/d}\rangle$. If $g$ represents a label of order dividing $d$, the homomorphism $T_d\to G$ sending $\tau^{n/d}$ to $g$ has graph
\[
                   \Delta_{d,g}=\langle(g,\tau^{n/d})\rangle\le\Gamma.
\]
The projection to $T_d$ is bijective, even when $|g|<d$. In the normalization of \eqref{eq:theta} the character of $\Q[\Gamma/\Delta_{d,g}]$ has row at $m$ equal to
\[
           \begin{cases}
             (n/d)[(g^{d/m})^G] & m\mid d,\\
             0 & m\nmid d.
           \end{cases}
\]
Indeed, if $z\in T_d$ has order $m$, the unique graph element above it has first coordinate conjugate to $g^{d/m}$ by rationality. Counting conjugators of $(s,z)$ into the graph and dividing by its size gives $|C_G(s)|n/d$ in the matching class. Outside $T_d$ no coset is fixed.

These graph characters satisfy the deletion congruences in \eqref{eq:rows}. Deletion is exact within $T_d$, and if it enters $T_d$ from outside, the deleted prime divides $n/d$. The congruences therefore persist when we subtract graph characters. Working in decreasing order of $d$ ensures that for each prime $r\mid n/d$ the residual row at $rd$ is already zero. Deletion forces each residual coefficient at $d$ to be divisible by every such $r$, hence by $n/d$ since $n$ is squarefree. A coefficient $c$ at $d$ is thus cleared by subtracting $c/(n/d)$ times the corresponding graph character without affecting any earlier row. All powers stay among the rational labels. The resulting expression has $30$ nonzero graph coefficients.

After cancellation of common rational simple summands in this difference of permutation characters, no negative summand can remain. Distinct rational simples cannot share an absolutely irreducible constituent upon scalar extension, since equivariant Hom commutes with field extension and the modules are semisimple. A negative summand would therefore give a negative multiplicity over an algebraic closure of $\Q_2$, contrary to Corollary~\ref{cor:local} at $2$. The remaining module $V$ has character $\Theta$, and the same comparison of characters identifies $V|_G$ with $\Q G$ and its completions with the required local spans.
\end{proof}

\subsection{The fixed space and integral freeness}

The local lattices now lie in the completions of one rational module. To obtain a global generator over $\Z G$ we must still control its locally free class. The freedom to change basis on $V^T$ is what permits this last step.

\begin{proposition}\label{prop:integral}
The module $V$ contains a full $\Z\Gamma$-lattice $L$ with $L|_G\simeq\Z G$.
\end{proposition}

\begin{proof}
We use Eisele--Margolis \cite[Lemma~6.1]{EM}, with the numbering of the linked preprint and the notation
\[
       A=\Q G,\qquad B=\Q\Gamma,\qquad
       \Lambda=\Z G,\qquad \Lambda'=\Z\Gamma,\qquad \mathcal D=\End_A(V).
\]
Inversion on the two group bases converts left modules to right modules compatibly. The lemma requires the Eichler condition for $A$, rank one over $A$, an idempotent of full central support in $\mathcal D$ whose corner lies in $\End_B(V)$, and a semilocal $\Lambda'$-lattice free of rank one on the smaller order.

Proposition~\ref{prop:rational} gives rank one over $A$. Since the nonabelian simple group $G$ has no generalized quaternion or binary tetrahedral, octahedral or icosahedral quotient, $A$ satisfies the Eichler condition by \cite[Theorem~4.5]{EM}. The natural candidate for the idempotent is the rational projection onto $V^T$,
\[
                         e_T=\frac1n\sum_{z\in T}z .
\]
Every element of $e_T\mathcal D e_T$ has image in $V^T$ and kills $(1-e_T)V$, so it commutes with $T$ and belongs to $\End_B(V)$. More importantly, every complex irreducible $G$-module occurs in $\C\otimes_{\Q}V^T$ by Corollary~\ref{cor:cross}. Thus $e_T f\ne0$ for every primitive idempotent $f$ of the \emph{center} of $\mathcal D$, precisely the full central support required by the lemma. The projection need only be rational, even at the primes dividing $n$.

For the semilocal lattice let $\pi$ be the finite set of primes where $\Lambda$ is nonmaximal, contained in the primes dividing $|G|$, and $\Z_\pi=\bigcap_{p\in\pi}\Z_{(p)}$ inside $\Q$. For $p\in\pi$, Proposition~\ref{prop:rational} identifies the local lattice $M_p$ with a lattice in $V_p=\Q_p\otimes_\Q V$. In fixed rational coordinates, for some $a$ and $r=\dim_\Q V$ we have
\[
                 p^a\Z_p^r\subseteq M_p\subseteq p^{-a}\Z_p^r .
\]
It follows by intersection and density that $N_p=V\cap M_p$ is a full $\Z_{(p)}\Gamma$-lattice with completion $M_p$. Its restriction to $G$ is free of rank one over $\Z_{(p)}G$. Indeed the module of $G$-homomorphisms from $\Z_{(p)}G$ to $N_p$ commutes with completion, by flatness and the finite system of equivariance equations. Approximating a completed isomorphism modulo $p$ preserves its unit determinant in lattice bases.

The intersection $N=\bigcap_{p\in\pi}N_p$ is a full $\Z_\pi\Gamma$-lattice. The coordinate bounds above give finite generation, and localization at $p$ recovers $N_p$ by clearing denominators at the other primes with an integer prime to $p$. The Chinese remainder theorem lifts a choice of generator in each $N_p/pN_p$ to a single vector of $N$. The map from $\Z_\pi G$ sending $1$ to this vector is surjective at every maximal ideal of the base by Nakayama's lemma and is an isomorphism by equality of ranks.

This verifies the hypotheses of \cite[Lemma~6.1]{EM}, which gives $L$. The role of full central support in that argument is worth recalling. In each completed simple factor the corner is nonzero, hence a matrix algebra over the same division algebra. Extending a corner automorphism $c$ by $1-e_T$ preserves its reduced norm under the identification of centers. Surjectivity of the reduced norm over finite local fields therefore permits every required norm correction by an automorphism commuting with $T$. In the proof of the lemma this makes the resulting ideal stably free, and Jacobinski cancellation under the Eichler condition gives actual freeness.
\end{proof}

\subsection{Recovering the unit}

The identity coefficient and the total mass of the rows now have separate roles. The former detects the order of the action, the latter its augmentation.

\begin{proof}[Proof of Theorem~\ref{th:main}]
Under a left $G$-isomorphism $\Z G\to L$, the action of $\tau$ commutes with left translations and hence is right multiplication by its value $u$ at $1$. The inverse operator supplies a two-sided integral inverse. For every $1\ne z\in T$ the trace $\Theta(1,z)$ is zero by Lemma~\ref{lem:rows}, whereas the identity operator has trace $|G|$. Thus the action is faithful and $|u|=231$.

On the line generated by $\sum_{g\in G}g$, right multiplication is multiplication by the augmentation. Projecting to this line by averaging over $G$ gives
\[
                  \eps(u)=\frac1{|G|}\sum_{s\in G}\Theta(s,\tau)
                           =\sum_{[s]}w_n(s)=1.
\]
Therefore $u\in V(\Z G)$. The diagonal count of Section~1 gives
$\eps_{(s^{-1})^G}(u^j)=w_{|\tau^j|}(s)$ for all $s,j$. These are exactly the prescribed rows since the supported classes are inversion-stable. Proposition~\ref{prop:absence} excludes this order in $G$.
\end{proof}

\subsection{Specifying a unit by rational conjugation}\label{sec:select}

The proof also specifies a unit by a terminating search. For definiteness we order field elements by their representatives in $[0,Q-1]$ and matrices lexicographically by rows, using least representatives for projective classes, conjugacy classes and cosets. The graph summands are ordered by decreasing divisor and then lexicographically by label. Semisimplicity and Proposition~\ref{prop:rational} give an injection of the negative permutation sum into the positive one and a $G$-isomorphism of the quotient with $\Q G$. Both are found by searching rational intertwining spaces for maps of full rank, using the first independent basis images for the quotient. In these coordinates $\tau$ acts by a rational right multiplier $u_0$.

A generator of the lattice in Proposition~\ref{prop:integral} gives a change of regular basis, hence an invertible $X\in\Q G$ for which $X^{-1}u_0X$ is integral. Its inverse is integral by finite order, and conjugation preserves augmentation. Thus enumeration by height terminates without requiring local idempotents. The height is the maximum of the absolute numerators and positive denominators in lowest terms. We take the first successful choice at each search, breaking ties lexicographically in row-reduced bases. These are rational matrix tests, with no practical bound on the running time.

\section{Two minus groups and their graph modules}\label{sec:graphs}

For $231$ we first prescribed the rows and recovered graph coefficients by subtraction. In the two minus groups we reverse the order of construction. A homomorphism from $C_{p^2}$ with image of order $p$ has a kernel that affects both the lower power rows and the projectives available for removal. Writing down the graphs first keeps the domain and the image visible.

Here $(Q,d,n)$ is one of the triples in Theorem~\ref{th:family}, $G=\POm^-_{2d}(Q)$ and $\Gamma=G\times T$, with $T=\langle\tau\rangle$ of order $n$. Our goal is again a lattice with character \eqref{eq:theta}.

\subsection{The sign and the center}

For both field sizes binary powering gives $3^{(Q-1)/2}\equiv-1\pmod Q$. As in Section~\ref{sec:classes}, every prime divisor is $1$ modulo $2^{256}$ and $Q<2^{512}$, proving primality. We have $10^{80}<Q<2^{400}$ and $Q\equiv1\pmod4$. The spinor norm of $-I$ is the discriminant of the form modulo squares, by taking the product of reflections in an orthogonal basis. Its quadratic character is the space sign times the quadratic character of $(-1)^d$. Thus $-I\notin\Omega$ and $G$ is the simple matrix group $\Omega^-_{2d}(Q)$ \cite{Carter,Taylor}. In particular the natural representation is available, and odd weights will matter.

For $m>1$ dividing $n$, a primitive $m$th root has Frobenius degree $f=\operatorname{ord}_m(Q)$. When inversion is absent among the Frobenius powers the orbit and its dual form a split block of half-dimension $f$. Otherwise $f=2h$ and one copy has half-dimension $h$ and minus sign. Indeed the adjoint on the eigenvalue field sends the eigenvalue to its inverse. By the nondegenerate trace pairing the form comes from a hermitian form over $\F_{Q^{2h}}/\F_{Q^h}$. Diagonalization and surjectivity of the norm reduce it to copies of the trace of the norm. One copy has
$1+(Q^{h-1}-1)(Q^h+1)$ zeroes, the minus count. Taking successive powers of $Q$ modulo $m$ gives the following table. The superscript records the sign.
\begingroup\setlength{\arraycolsep}{4pt}
\[
\begin{array}{c|rrrrrrrr}
 m&3&5&9&15&25&45&75&225\\\hline
 Q_1&1^-&2^-&3^-&4^+&10^-&12^+&20^+&60^+
\end{array}
\qquad
\begin{array}{c|rrrrrrr}
 m&3&5&11&15&33&55&165\\\hline
 Q_2&1^-&2^-&5^+&4^+&10^+&20^+&20^+
\end{array}
\]

\endgroup
\begin{proposition}\label{prop:minus-absence}
In both cases $n\notin\omega(G)$.
\end{proposition}
\begin{proof}
An element of order $n$ would be semisimple. For $225$ the entries at $75$ and $225$ both exceed thirteen, so the block carrying $25$ must be pure. It leaves exactly three units of half-dimension for $9$, forcing two minus blocks as in the introduction. For $165$ every mixed block costs strictly more than the separate blocks for its primes. The three pure blocks fill the space with signs $-,-,+$. In either case their product is plus, contrary to the prescribed form.
\end{proof}

\subsection{Labels and powers}

The coordinates are ordered as $(3,5)$ or $(3,5,11)$. A nonnegative entry $a$ at $p$ counts copies of the block of all nontrivial $p$th roots. For $225$ we also use the symbol $-1$ for one block of all primitive $p^2$th roots. In the notation of the Weyl formula this means $k_{p^2}=1$ and $k_p=0$. Each block is a single orbit up to inversion. All labels below leave at least two fixed dimensions, to which we give the complementary sign. The resulting representatives $g_t$ have odd order and hence trivial determinant and spinor norm. The zero tuple is denoted by $0$.

The proof of Lemma~\ref{lem:classes} still applies since even a nonsplit fixed plane represents both square classes by the norm map. Thus each label specifies one rational $G$-class and different labels give different classes. We denote the effect of a $j$th power by $t^{[j]}$. In the $p$-coordinate a $p$th power sends $-1$ to $p$ and every nonnegative entry to zero, leaving the other coordinates unchanged. This follows because each nontrivial $p$th root has $p$ primitive $p^2$th roots above it.

\subsection{The graph coefficients}

For $a\mid n$ and $|g_t|\mid a$ let $[t]_a$ be the permutation lattice on the left cosets of $\langle(g_t,\tau^{n/a})\rangle$ in $\Gamma$. We can redistribute coefficients on two coordinates while preserving every primary projection, just as for the rows at $21$ and $231$. If $t$ has exactly two nonzero entries and $t',t''$ retain them one at a time, the required cancellation is built into the difference
\[
 R_a(t)=[t]_a-[t']_a-[t'']_a+[0]_a.
\]
The four terms cancel in pairs under either projection, even after any power map. Thus we can add integer multiples of these differences to a simple initial sum with the required projections. For the set $\primes$ of prime divisors of $n$, let $t_p$ have its only nonzero entry at $p$, equal to $-1$ for $225$ and $1$ for $165$. The initial sum is
\[
                 \sum_{p\in\primes}[t_p]_n+(1-|\primes|)[0]_n .
\]
Let $g_{a,t}$ be the coefficient of $[t]_a$ after collection in the resulting signed sum $M$. The coset count of Proposition~\ref{prop:rational} holds for any cyclic domain, including $|g_t|<a$. A graph contributes at order $m$ precisely when $m\mid a$, with the index $n/a$ as multiplier. Thus the character has the form \eqref{eq:theta} with
\begin{equation}\label{eq:graphrows}
 w_m=\sum_{m\mid a\mid n}\frac na\sum_t g_{a,t}\,\delta_{t^{[a/m]}} .
\end{equation}
Here $\delta$ denotes point mass. Each $w_m$ has mass one and projects in each coordinate to the corresponding power of the top block. In particular $P_{m/p}w_m=w_p$ for $p\mid m$, and $w_1$ is concentrated at $0$.

For $225$ only the three differences with domain of order $225$ affect the full row. They leave
\[
 w_{225}=\delta_{(-1,4)}+\delta_{(2,-1)}-\delta_{(2,4)} .
\]
The labels have orders $45,75,15$, respectively. Raising the representatives to the fifteenth power sends only the last label to the identity, accounting for the $-1$ in the introduction. To calculate $w_{15}$ itself we must include all four domains in \eqref{eq:graphrows}. At the identity the terms from $a=225,75,45,15$ contribute $-1,6,-5,0$, respectively, and cancel.

Tables~\ref{tab:225} and~\ref{tab:165} give all the coefficients of the differences before multiplication by the subgroup index.

\begin{table}[htbp]
\centering
\caption{Order $225$. A triple $(i,j,c)$ adds $cR_a((i,j))$.}\label{tab:225}
\smallskip
\small
\begin{tabular}{@{}r@{\qquad}lllll@{}}
\toprule
$a$&\multicolumn{5}{l}{Triples $(i,j,c)$}\\\midrule
$225$&$(-1,4,1)$&$(2,-1,1)$&$(2,4,-1)$\\
\addlinespace[3pt]
$75$&$(1,-1,5)$&$(1,4,-5)$&$(2,-1,-3)$&$(2,4,3)$\\
\addlinespace[3pt]
$45$&$(-1,1,-2)$&$(-1,2,-1)$&$(-1,3,3)$&$(-1,4,-1)$&$(1,1,-4)$\\
&$(1,2,-1)$&$(1,3,2)$&$(1,4,-7)$&$(1,5,10)$&$(2,1,4)$\\
&$(2,2,-5)$&$(2,4,-1)$&$(3,2,5)$&$(3,3,-2)$&$(4,1,-2)$\\
&$(4,2,-10)$&$(4,3,8)$&$(5,1,2)$&$(5,2,9)$&$(5,3,-9)$\\
&$(6,1,1)$&$(6,2,1)$&$(7,1,-2)$&$(7,2,-2)$&$(8,1,1)$\\
&$(9,1,3)$\\
\addlinespace[3pt]
$15$&$(1,1,1)$&$(1,2,-2)$&$(1,4,-1)$&$(1,5,1)$&$(2,1,1)$\\
&$(2,3,-1)$&$(2,4,-1)$&$(2,5,1)$&$(3,1,2)$&$(3,2,-1)$\\
&$(3,3,3)$&$(3,4,-1)$&$(4,2,1)$&$(4,3,-2)$&$(5,1,-3)$\\
&$(5,2,2)$&$(6,1,1)$&$(6,2,-2)$&$(7,2,2)$&$(9,1,-1)$\\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[htbp]
\centering
\caption{Order $165$. For each $t$ add $bR_{165}(t)+cR_a(t)$, where $a$ is the product of the two primes present in $t$.}\label{tab:165}
\smallskip
\begin{tabular}{@{}crrr@{\qquad\qquad}crrr@{}}
\toprule
$t$&$a$&$b$&$c$&$t$&$a$&$b$&$c$\\\midrule
$\lab{011}$&$55$&$1$&$0$&$\lab{210}$&$15$&$7$&$-2$\\
$\lab{101}$&$33$&$11$&$-2$&$\lab{220}$&$15$&$-7$&$2$\\
$\lab{110}$&$15$&$0$&$-1$&$\lab{310}$&$15$&$-5$&$2$\\
$\lab{120}$&$15$&$-6$&$0$&$\lab{320}$&$15$&$7$&$-3$\\
$\lab{130}$&$15$&$-4$&$2$&$\lab{510}$&$15$&$-2$&$1$\\
\bottomrule
\end{tabular}
\end{table}

In the order-$225$ construction the four-term differences together contribute $1$ at the identity in each of $w_{225},w_{75},w_{45}$, cancelling the initial $-1$. For $165$ the full coefficients $b$ sum to $2$, and for each pair the surviving differences sum to $1$ after including the graph indices. A difference vanishes when one of its coordinates dies. Together with the primary projections and the calculation at $15$, this gives $w_m(0)=0$ for all $m>1$ in both examples.

For the local estimates we shall need the sizes of the graph coefficients and the row norms. Direct summation gives
\[
\begin{array}{c|r|r|l}
 n&\#\{(a,t):g_{a,t}\ne0\}&\sum_{a,t}(n/a)|g_{a,t}|&
 (\norm{w_m}_1)_{m\mid n}\ \text{in increasing order}\\\hline
 225&79&1483&1,1,1,1,719,1,731,59,3\\
 165&31&335&1,1,1,1,171,1,1,75
\end{array}
\]
We use $K=10^5$ for a common upper bound on the weighted graph sum and on every row norm. At most sixteen primary labels, including the identity, occur at any one prime among the graphs and their powers. Every such primary label has at least four fixed dimensions, by the block widths in the tables.

\section{Local realization at a repeated prime}\label{sec:layers}

The domain of a graph determines where its induced character can be nonzero. Its image determines which projective summands we can remove. When the domain has order $p^2$ and the image has order $p$, the multiplicity spaces may contain blocks free over the quotient but too short to split off as projectives for the full cycle.

For a coefficient prime $p$ let $R=\Z_p$ and $T=P\times Y$ with $P=\langle x\rangle$ the Sylow $p$-subgroup, $m=|Y|$ and $E=G\times Y$. As in Section~\ref{sec:local}, we describe projective covers by their coordinates over $\Bbbk=\overline{\F}_p$. We identify each vector with its virtual projective character. All differences and divisibilities below are in the Grothendieck group of projective lattices over $R$.

\subsection{The target on the prime-to-\texorpdfstring{$p$}{p} factor}

The restriction of $M$ to $E$ is virtual projective. Each stabilizer projects injectively into $Y$, so its trivial module is projective by averaging. For a simple $\Bbbk G$-module $S$ with $D=\dim S$ and a character $\eta$ of $Y$, projective duality gives the target vector
\begin{equation}\label{eq:target}
 a(S,\eta)=\frac1m\sum_{y\in Y}\eta(y^{-1})
                 \sum_t w_{|y|}(t)\varphi_S(g_t^{-1}).
\end{equation}
The centralizer orders cancel against the class sizes, and for $S=\one$ the row masses give $\mathbf1_{\eta=1}$. For nontrivial $S$ and $p\ne Q$ the identity contributes $D/m$. Both the error from the other classes and the multiplicity left after removing projectives must be small compared with this term. We shall use the following estimates with $\epsilon=10^{-60}$, proved in Sections~\ref{sec:minus-traces} and~\ref{sec:minus-weyl}.
\begin{enumerate}
\item For $p\ne Q$ and $S\ne\one$ every nonidentity row label, when $p$-regular, has absolute trace at most $\epsilon D$. The same estimate holds in characteristic zero. For a nontrivial simple module the resulting bounds on the target are
\begin{equation}\label{eq:targetbound}
       D(1/m-K\epsilon)\le a(S,\eta)\le D(1/m+K\epsilon).
\end{equation}
Indeed $y=1$ contributes $D/m$, and every other row avoids $0$.
\item For $p\mid n$ and $S\ne\one$, each nontrivial primary image $h$ of $p$-power order in the graphs satisfies $f_h(S)\le\epsilon D$, where $f_h$ counts dimensions remaining after deleting the free blocks on $\langle h\rangle$.
\item For $p=Q$ all coefficients in \eqref{eq:target} are nonnegative.
\end{enumerate}
Consequently $a$ gives an actual projective $W$ over $RE$ by Frobenius descent as in Section~\ref{sec:local}. Its restriction to $G$ is projective with the regular character and hence is $RG$. This settles the case $P=1$. We assume $p\mid n$ for the rest of the section.

\subsection{The domain and image of a graph}

We group the graphs according to their $p$-domain $L\le P$ and, for $L\ne1$, the conjugacy class of the image of a fixed generator $x_L$. After conjugation we may take the same representative $h$ for this image throughout the class. Although the complementary domains $Y_0\le Y$ may differ, their images all centralize $h$. The graphs on $Y_0$ therefore give permutation modules for $C\times Y$, where $C=C_G(h)$. They are projective by averaging. We denote their sum with the original signed coefficients by $V_{L,h}$.

Letting $x_L$ act by $h^{-1}$ on $V_{L,h}$ and inducing first to $E\times L$, then to $E\times P$, recovers the corresponding part of $M$. Indeed the stabilizer of the identity coset after extension is exactly the original graph on $L\times Y_0$. Induction in stages thus avoids any assumption that $C_G(h)=C_G(h^p)$. Terms with $L=1$ are already virtual product projectives.

By Frobenius reciprocity the multiplicity of the cover of $U\otimes\eta$ in an unsigned graph module is the dimension of a fixed space in $U\otimes\eta$, at most $\dim U$. Thus the corresponding coefficient of $V_{L,h}$ has absolute value at most $K\dim U$. Separating positive and negative coefficients only after summation gives two vectors with disjoint support. Both descend to $R$, and for fixed $\eta$ their modules together are a summand of $K$ regular $C$-modules after splitting and reduction.

Only graphs with $L=P$ contribute at $(s,y,x)$, and we take $x_P=x$. After forgetting the action of $x$, the graphs with image $h$ at $x$ give the signed $E$-vector $U_h=\Ind_{C\times Y}^E V_{P,h}$, where $C=C_G(h)$. Denoting the prime-to-$p$ part of $g_t$ by $(g_t)_{p'}$, we have
\[
 U_h(S,\eta)=\frac1m\sum_{y\in Y}\eta(y^{-1})
       \sum_{t:\,(g_t)_p\in h^G}
       w_{|P||y|}(t)\,\varphi_S\bigl((g_t)_{p'}^{-1}\bigr).
\]
Indeed, Frobenius reciprocity pairs a single graph on $Y_0$ with $S|_C\otimes\eta$, whether or not $S|_C$ is semisimple. The contribution vanishes for $y\notin Y_0$. If $y\in Y_0$ has image $c$, then $xy$ has image $hc$. The graph character on $C\times\{y\}$ is $[Y:Y_0]|C_C(c)|$ on the class of $c$ and zero elsewhere. In the average over $C$ the class size cancels the centralizer factor, leaving $[Y:Y_0]\varphi_S(c^{-1})$. Since $[Y:Y_0]=n/(|P||Y_0|)$ is exactly the index in \eqref{eq:graphrows}, summing with the graph coefficients gives the formula.

At $h=1$ we have $U_1=V_{P,1}$. For $S\ne\one$ it follows that
\begin{equation}\label{eq:identitycost}
                |V_{P,1}(S,\eta)|\le K\epsilon D ,
\end{equation}
since even at $y=1$ the row misses the identity. Taking $S=\one$ gives the coefficients of $V_{P,h}$ at the trivial $C$-simple as the Fourier coefficients of the fibre masses. The primary marginal therefore gives exactly one positive line at the distinguished full-order image and trivial $\eta$, with zero at every other such coordinate. For a smaller domain $L$, induction to $P$ introduces a further factor $[P:L]$ at $x_L$.

\subsection{The cost of realizing signs}

The proof of Lemma~\ref{lem:remove} applies to a cyclic group of any $p$-power order $r$. On a multiplicity space the generator minus one acts through $\Bbbk[X]/(X^r)$, so the free blocks are precisely those of length $r$. The same lifting argument splits them off the lattice as product projectives. Each such summand contributes a multiple of $r$ to the $E$-vector and has zero trace wherever the cyclic coordinate is nonidentity.

The acting cycle may be a quotient of $L$ of order $r$ provided $h^r=1$. For a signed centralizer vector $V=V^+-V^-$ extended by the action of $h^{-1}$, the augmentation ideal $I_r$ of this cycle over $R$ gives the replacement
\begin{equation}\label{eq:signreplace}
                 V^+\oplus(V^-\otimes_R I_r),
\end{equation}
followed by induction to the product of $E$ with the acting cycle and removal of product projectives. Since $I_r$ has rank $r-1$ and trace $-1$ off the identity, the total change in the $E$-vector is divisible by $r$. Traces are preserved at every element whose image in the acting cycle is nonidentity. After inflation to $L$ the possible change is therefore confined to the kernel.

If $|h|=r$, the remaining multiplicity at $S\otimes\eta$ is at most
\begin{equation}\label{eq:costr}
                              (r-1)K f_h(S).
\end{equation}
Indeed the two Hom spaces before tensoring form a cyclic summand of $K$ copies of $S|_{\langle h\rangle}$, as in Proposition~\ref{prop:cost}. Inverse precomposition acts as $h$ on the target and the $C$-linear splitting of the source respects this action. Diagonal tensoring by the dual augmentation ideal preserves freeness and increases the nonfree dimension by at most a factor $r-1$. At $h=1$ the corresponding bound is $(r-1)|V(S,\eta)|$, controlled by \eqref{eq:identitycost} when $L=P$.

When $|P|=p$ we can work over $P$ itself. The full-domain terms in \eqref{eq:signreplace} give every trace with nonidentity $P$-coordinate, since the omitted terms with $L=1$ are product projectives with signs. The resulting $E$-vector agrees with $a$ modulo $p$ and is bounded by $16(p-1)K\epsilon D$ for $S\ne\one$. For $S=\one$ the positive line above is nonfree and gives exactly the target.

\subsection{Why the full cycle does not suffice}

For $n=225$ we have $|P|=p^2$. The difficulty with applying \eqref{eq:signreplace} over $P$ can be seen on a single fibre, that of the image $h$ of order $p$ labelled $(2,0)$ at $3$ or $(0,4)$ at $5$. In $U_h(S,1)$ the terms with trivial prime-to-$p$ part come only from $|y|=\sqrt m$, since neither $w_{p^2}$ nor $w_{225}$ has an entry at $h$.

The full domain contributes $-1$ to each of the two entries we need. Indeed, the fifth power sends $(2,4)$ to $(2,0)$ and the third sends it to $(0,4)$. In Table~\ref{tab:225} each $R_{45}((2,j))$ subtracts a copy of $(2,0)$ and each $R_{75}((i,4))$ subtracts a copy of $(0,4)$. Including the respective indices $5$ and $3$ in \eqref{eq:graphrows} gives
\[
 w_{45}(2,0)=-1-5(4-5-1)=9,\qquad
 w_{75}(0,4)=-1-3(-5+3)=5.
\]
There are four elements of order five in $C_{25}$ and two of order three in $C_9$. Their contributions to $U_h(S,1)$ from the label $h$ alone are the following multiples of $D/m$.
\[
\begin{array}{c|c|c|c|c}
 p&m&h&\text{entry}&\text{sum before division by }m\\\hline
 3&25&(2,0)&w_{45}(h)=9&4\cdot9=36\\
 5&9 &(0,4)&w_{75}(h)=5&2\cdot5=10
\end{array}
\]
For $S\ne\one$ the other terms together have absolute value at most $K\epsilon D$ after averaging. The positive part alone therefore contributes at least $(36/25-K\epsilon)D$ at $3$ and $(10/9-K\epsilon)D$ at $5$. By \eqref{eq:targetbound} the respective targets are at most $(1/25+K\epsilon)D$ and $(1/9+K\epsilon)D$. Yet the positive part factors through a quotient of order $p$, so none of its Jordan blocks has length $p^2$. Adding direct summands leaves these shorter blocks intact. Removal over the full cycle thus cannot suffice in this construction. We instead remove projectives over its quotient of order $p$.

\subsection{Removing projectives over the quotient}\label{sec:quotient}

Let $H=\langle x^p\rangle$ be the kernel of the quotient map to the cycle $B=P/H$ of order $p$. The only $p$-domains in Table~\ref{tab:225} are $P$ and $H$. To keep track of all three pieces entering the local correction at $p$, the $E$-character contributions transform as follows:
\[
\begin{array}{l|l|l}
\text{Source}&\text{Original}&\text{After correction}\\\hline
\text{Faithful full-domain images}&f&f+p^2A\\
\text{Short full-domain images}&u&u+pz\\
\text{Kernel-domain images}&pv&p(v-z+pC')
\end{array}
\]
We now construct the three terms in order. Among the graphs on $P$, those whose image has order $p^2$ still admit \eqref{eq:signreplace} over $P$ itself. If their original $E$-vector is $f$, the result has vector $f+p^2 A$ for an integral virtual projective $A$, with all nonidentity $P$-traces unchanged, including those on $H\setminus\{1\}$.

For the remaining graphs on $P$ we have $h^p=1$, so the action factors through $B$. Their signed $E$-vector is $u=\sum_{h^p=1}U_h$, with one summand per class, including $h=1$. Over $B$ we may apply \eqref{eq:signreplace} and split off the blocks of length $p$ that removal over $P$ would leave behind. After inflation to $P$ the resulting $E$-vector satisfies
\begin{equation}\label{eq:d0}
             d_0=u+pz,\qquad 0\le d_0(S,\eta)\le C_0\epsilon D
                \quad(S\ne\one),\qquad C_0=16\cdot5K .
\end{equation}
Here $z$ is an integral virtual $RE$-projective by divisibility of both changes by $p$, and the estimate follows from \eqref{eq:costr} at $r=p$ and \eqref{eq:identitycost}. At $S=\one$ both $u$ and $d_0$ vanish since the distinguished image has order $p^2$, so $z$ vanishes there as well.

Inflation preserves the prescribed traces outside $H$. On the summands giving $u$ and $d_0$ the kernel $H$ acts trivially. Thus the change in their $E$-character is $pz$ at \emph{every} element of $H$, including the identity. The faithful images contribute the additional change $p^2 A$ only at the identity. The factor $p=[P:H]$ in $pz$ suggests inducing a correction from $H$. To see its size we must sum over all images of order dividing $p$. For $y$ of order $b\mid m$ the relevant identity coefficient is
\[
 \sigma_p(b)=\sum_{\substack{t:\, |(g_t)_p|\mid p\\(g_t)_{p'}=1}}
                          w_{p^2 b}(t),
\]
as follows by retaining just the terms with $(g_t)_{p'}=1$ in the formula for $U_h$. From \eqref{eq:graphrows} we obtain
\[
\begin{array}{cc|rrr|r}
p&m&\sigma_p(1)&\sigma_p(\sqrt m)&\sigma_p(m)&\sum_{y\in Y}\sigma_p(|y|)\\\hline
3&25&0&-6&0&-24\\
5&9&0&5&0&10
\end{array}
\]
At $p=3$ the contribution $36$ came from the single label $(2,0)$. For each of the four elements of order five, summing instead over all the labels $(i,0)$ with $2\le i\le9$ in $w_{45}$ gives
\[
                     9-15+20-10-10+20-5-15=-6,
\]
and hence $\sigma_3(5)=-6$, for a total of $-24$. At $p=5$ the two elements of order three each contribute $5$.

The nonidentity prime-to-$p$ parts in these fibres occur as labels on taking $p$th powers. By Section~\ref{sec:minus-traces} their total contribution to $u(S,1)/D$ has absolute value at most $K\epsilon$ for every nontrivial $S$. Thus $u(S,1)/D$ lies within $K\epsilon$ of $-24/25$ at $3$ and of $10/9$ at $5$. Since $pz=d_0-u$, \eqref{eq:d0} gives
\begin{equation}\label{eq:witness}
 \begin{aligned}
 p=3:\quad &\left|\frac{z(S,1)}D-\frac8{25}\right|
                     \le (C_0+K)\epsilon/3,\\
 p=5:\quad &\left|\frac{z(S,1)}D+\frac2{9}\right|
                     \le (C_0+K)\epsilon/5 .
 \end{aligned}
\end{equation}
The two corrections therefore have opposite signs, even though the excess on each of the two individual fibres was positive.

\subsection{Induction from the kernel}

A character induced from $H$ to $P$ vanishes off $H$ and restricts to $p$ copies of the original character. We can therefore compensate for $pz$ by subtracting $z$ once on $H$. The identity fibre is the place to do this, since its centralizer is $G$ and the correction is an $E$-projective vector. With $x_H=x^p$ we leave $V_{H,h}$ unchanged for $h\ne1$ and put
\begin{equation}\label{eq:correct}
                         V'_{H,1}=V_{H,1}-z
\end{equation}
before separating signs, with trivial $H$-action. The change after induction is precisely $-pz$ on $H$ and zero elsewhere.

Although $z$ is large by \eqref{eq:witness}, the difference in \eqref{eq:correct} can be estimated directly at $x^p$ by restricting to $p$-regular elements of $G$. Let $Z(s,y)$ equal $\Theta(s,yx^p)$ for $p$-regular $s$ and zero otherwise. A full-order image of $P$ requires $s_p$ conjugate to a nontrivial $p$th power, and a nonidentity image of $H$ also requires $s_p\ne1$. All remaining terms are projective on $E$ and trivial on $H$, hence vanish for $p$-singular $s$. The restriction therefore isolates precisely the two terms involved in the correction,
\begin{equation}\label{eq:regularZ}
                Z=u+p V_{H,1}=d_0+p V'_{H,1}
\end{equation}
as virtual $E$-projectives. The first equality comes from the original graphs and the second from \eqref{eq:d0} and \eqref{eq:correct}. Since the rows at $p|y|$ avoid the identity, projective duality bounds $|Z(S,\eta)|$ by $K\epsilon D$ for $S\ne\one$. Solving for the corrected vector gives
\begin{equation}\label{eq:vprime}
                  |V'_{H,1}(S,\eta)|\le (K+C_0)\epsilon D/p .
\end{equation}
The cancellation in \eqref{eq:correct} is essential here, since neither $V_{H,1}$ nor $z$ need be small separately.

For $S=\one$ we can read the fibre masses directly at $x^p$ for each $y$. The $P$-domain contribution is its marginal at $x$ pushed forward by $h\mapsto h^p$, since raising the prime-to-$p$ coordinate to $p$ preserves its order and all the relevant classes. This is already the prescribed marginal at $p|y|$, leaving zero mass in every $H$-domain fibre. Division by the induction index and averaging as above give zero coefficients on all trivial centralizer simples, a property preserved by \eqref{eq:correct}.

Only now do we separate signs and remove projectives over $H$ as in \eqref{eq:signreplace}. The traces still agree at nonidentity elements of $H$ after induction, and the induced terms vanish off $H$. On the $E$-vector the change is a multiple of $p$ before induction and hence of $p^2$ afterwards. For $S\ne\one$ the nonidentity images contribute at most $5\cdot16\cdot5K\epsilon D$ by \eqref{eq:costr} and induction. At the identity image the index cancels the divisor $p$ in \eqref{eq:vprime}. Allowing a factor $p-1$ for the augmentation ideal bounds this contribution by $5(K+C_0)\epsilon D$.

\subsection{Completing the local lattice}

The same cancellation that restores the traces also restores divisibility by $|P|$. Denote by $v$ the original signed vector of the $H$-domain terms on $E$ before induction to $P$, and by $d_*$ the combined actual vector after the operations. For $|P|=p^2$ we have, for some virtual projective $C'$,
\[
 \begin{aligned}
 a&= f+u+pv,\\
 d_*&=(f+p^2 A)+(u+pz)+p(v-z+pC')=a+p^2(A+C').
 \end{aligned}
\]
For $|P|=p$ the corresponding congruence modulo $p$ was proved above. In both cases $d_*(\one,\eta)=a(\one,\eta)$ because just one positive line survives at trivial $\eta$. At nontrivial $S$ our common bound is
\[
\begin{aligned}
 d_*(S,\eta)&\le [16\cdot25K+C_0+5\cdot16\cdot5K+5(K+C_0)]\epsilon D\\
             &=128\,500\,000\,\epsilon D<(1/m-K\epsilon)D\le a(S,\eta).
\end{aligned}
\]
Thus $(a-d_*)/|P|$ is a nonnegative Frobenius-invariant integral vector. The corresponding $RE$-projective tensored with $RP$ supplies exactly the missing $E$-multiplicities and has zero trace off $E$. Adding it leaves a lattice restricting to $W$ on $E$, hence free of rank one over $RG$. It remains to establish the character estimates used in this construction.

\section{Trace bounds for the minus groups}\label{sec:minus-traces}

The bound on $d_*$ requires information about free cyclic summands as well as character values. In cross characteristic both follow from the argument with moved weight spaces in Section~\ref{sec:cross}. The change of sign of the form affects the choice of the abelian subgroup, particularly when the fixed space is an anisotropic plane. In defining characteristic we shall again use root strings outside the bottom alcove.

\begin{proposition}\label{prop:minus-cross}
Let $S$ be a nontrivial simple module of dimension $D$ in characteristic different from $Q$, including zero. On every nonidentity row label and every nonidentity primary part of a graph label or its powers the absolute trace is at most $\epsilon D$ whenever defined. In characteristic $p\mid n$ the nonfree dimension $f_h(S)$ for each such $p$-part $h\ne1$ is at most $\epsilon D$.
\end{proposition}

\subsection{Singular planes in the whole space}

The hyperbolic basis used in \eqref{eq:root} cannot span a minus space. To obtain a generating family in the whole space, we associate to every totally singular plane $A=\langle u,v\rangle$ the subgroup $X_A$ of maps
\[
       w\longmapsto w+a\big((w,u)v-(w,v)u\big),\qquad a\in\F_Q .
\]
It depends only on $A$ and lies in $\Omega$ by odd order. Planes sharing a line in a totally singular three-space give a commuting pair $X,Y$ with product an additive plane. As in Section~\ref{sec:cross}, the special linear group on the unshared directions acts transitively on the nontrivial characters of this product. Consequently
$\dim S^X-\dim S^{XY}\le D/(Q+1)$.

Any two totally singular planes are at distance at most four under this adjacency. In the perpendicular of their sum, a nondegenerate complement to the radical has dimension at least $2d-8\ge8$. It contains a totally singular plane disjoint from and perpendicular to both original planes. Each original plane is two steps from this intermediate one, via the span of a line in each.

Conjugation invariance and simplicity imply that the $X_A$ generate $G$. At most $\log_2|G|\le26^2\cdot400$ of them suffice, since each strict enlargement of the generated subgroup at least doubles its order. Along a path from a prescribed $X$ to any one of these generators the intersection of fixed spaces loses at most $4D/(Q+1)$ dimensions. After all paths have been included, the intersection is $S^G=0$. Hence
\begin{equation}\label{eq:minusroot}
                       \dim S^X\le\frac{4\cdot26^2\cdot400}{Q+1}D .
\end{equation}

\subsection{When the fixed space contains a hyperbolic plane}

If a nonidentity $s$ fixes a hyperbolic pair, the line stabilizer of Section~\ref{sec:cross} supplies an additive $Q$-subgroup normalized by $s$. On the orthogonal complement $V$ of the pair, of dimension $l=2d-2$, the additive parameters and their duals both transform by $s|_V$. Since the subgroup contains some $X_A$, \eqref{eq:minusroot} bounds the zero weight. Witt extension with determinant and spinor correction again gives transitivity of $\Omega(V)$ on nonzero vectors of each norm. A hyperbolic pair in $V$ gives at least $(Q-1)Q^{l-2}$ vectors in each such orbit. As the nontrivial eigenvalues occur in inverse pairs, $s$ fixes a subspace of dimension at most $l-2$ in $V$. Thus the nonzero fixed weights account for at most $D/(Q-1)$ dimensions.

This argument covers every fixed space of dimension at least four, in particular those of all nontrivial primary parts used here. For freeness at $h$ we choose the pair in the fixed space of $h$ itself and count weights fixed by $s=h^{|h|/p}$. For $225$ the only row labels with just two fixed dimensions are $(2,-1)$ and $(2,5)$. Both have moving part of minus type, so even in these cases the fixed plane is split.

\subsection{The exceptional fixed planes in dimension sixteen}

In dimension sixteen an eleven-block supplies an invariant totally singular irreducible $5$-space $U$. The alternating maps $U^*\to U$ on its hyperbolic completion form the additive group of $\bigwedge^2 U$, containing a plane subgroup $X_A$. Since no two eigenvalues on $U$ are inverse, only the zero weight is fixed on the dual.

Without an eleven-block a nonsplit fixed plane requires $a+2b=7$ and $a+b$ even. The two possibilities in the rows are $(1,3,0)$ and $(5,1,0)$. In the first case the three five-blocks have a hermitian isotropic line over $\F_{Q^4}$. In the second the five three-planes have a totally isotropic hermitian $2$-space over $\F_{Q^2}$. Indeed the Witt index in hermitian dimension $j$ is $\lfloor j/2\rfloor$. Each gives an invariant totally singular $4$-space $U$ with an invariant dual partner. Its eigenvalues are the four primitive fifth roots in the first case, and two copies of each nontrivial cube root in the second. In either case $s$ acts nontrivially on $\bigwedge^2 U$.

In these two cases $\bigwedge^2 U^*$ may contain nonzero fixed weights. The fixed subspace is proper, and we claim that it contains at most a fraction $48/Q$ of any nonzero $\SL(U)$-orbit. Since $\SL(U)$ acts contragrediently on the dual partner and lies in $\Omega$, the weight multiplicities are constant on each such orbit.

To explain the constant $48$, we show that every basis wedge is in the span of the images of a fixed $v\ne0$ under products of at most four elementary transvections. In coordinates on $U^*$, subtracting the identity from an elementary transvection of parameter one replaces a specified index by another. It kills a wedge if the original index is absent or the new index is already present. Given a nonzero coefficient of $v$ at a pair $i,j$, replacing $i$ and $j$ successively by the two complementary indices isolates a nonzero multiple of a single wedge. Two more replacements suffice to obtain any desired basis wedge.

Expanding these differences uses products of at most four transvections. A single word in $48$ parameters includes all these products. It consists of four consecutive lists of the twelve elementary transvections on $U^*$, with independent parameters. We recover a given product by using at most one transvection from each list and setting the unused parameters to zero. As the parameters vary, the images of $v$ under the word thus span $\bigwedge^2 U^*$. Each transvection acts on this space by a matrix linear in its parameter.

A nonzero functional vanishing on the fixed subspace therefore gives a nonzero polynomial in the parameters of total degree at most $48$ when evaluated on the image of $v$. For independent uniform parameters the polynomial vanishes with probability at most $48/Q$ by the elementary polynomial zero bound. Averaging over uniform $v$ in the orbit proves the claim, since each fixed word permutes the orbit.

\begin{proof}[Completion of the proof of Proposition~\ref{prop:minus-cross}]
In all cases the dimension on fixed weights is at most
\[
 D\left(\frac{4\cdot26^2\cdot400}{Q+1}+\frac{100}{Q-1}\right)<\epsilon D.
\]
On a moved orbit of a regular element, the lifted eigenvalues of each return string sum to zero as in Proposition~\ref{prop:cross}. For $h$ of $p$-power order, every orbit moved by $h^{|h|/p}$ has full length $|h|$ and gives free blocks by transporting a basis. All other spaces are covered by the fixed-weight estimate for $h^{|h|/p}$.
\end{proof}

\subsection{Defining characteristic outside the bottom alcove}

In characteristic $Q$ we consider the inflation of $S$ to the finite spin group. Steinberg's classification applies to the simply connected group also with the diagram twist of type $D_d$ \cite[Theorem~2.3]{Luebeck}, \cite[\S1.3]{McNinch}. Since $Q$ is prime, $S$ is the restriction of a $Q$-restricted simple $L(\lambda)$. The kernel of $\Spin\to\SO$ belongs to the finite spin group and acts trivially. Thus the weight belongs to the character lattice of the diagonal torus of $\SO$, giving
\[
 \lambda\in\Z^d,\qquad \lambda_1\ge\cdots\ge\lambda_{d-1}\ge|\lambda_d|.
\]
There is no parity restriction. Here $\rho=\rk{d}$ and $\theta=e_1+e_2$, the maximum root height is $h=2d-3$ and the number of roots is $R_0=2d(d-1)$.

For $\pair{\lambda+\rho}{\theta}\ge Q$ the argument of Section~\ref{sec:def} applies with thresholds
\[
                  H=10^{13},\qquad J=10^{26},\qquad L=10^{39},\qquad M=10^{54}.
\]
The root strings of Lemma~\ref{lem:strings} and the paths of length at most two use only the algebraic root system. For the event that all root pairings lie within $L$ of $Q\Z$, the injectivity proof of Lemma~\ref{lem:inject} applies because
$\pair{\lambda}{\rho}\ge Q-h>R_0hM$ and $2M<Q$. The two opposite extremal pairings cannot lie in the interval accessible by ordered monomials with exponents below $j\le M$. The event therefore has probability at most $R_0(2L+1)/M$. At a nonidentity label some root has nontrivial value, of order dividing $n$. Summing over the short strings and then bounding the remaining geometric sums gives
\[
 \frac{|\varphi_S(s)|}{D}
 \le \frac{225}{H}+R_0\left(\frac{2H+1}{J}+\frac{2J+1}{L}
                        +\frac{2L+1}{M}\right)<\frac1{225K}.
\]
This suffices for positivity in \eqref{eq:target}. Inside the open bottom alcove the simplicity and character statements in Section~\ref{sec:def} reduce the problem to the following Weyl inequalities.

\section{Weyl inequalities in ranks eight and thirteen}\label{sec:minus-weyl}

Throughout this section an integral dominant weight means a dominant $\lambda\in\Z^d$ in the orthogonal coordinates of Section~\ref{sec:minus-traces}. Both parities of $|\ell|$ occur, and half-integral spin weights are excluded. We retain $\ell,b,\Delta,T_m,c_m(j)$ from Section~\ref{sec:weyl}. For $p=Q$ in the bottom alcove, the coefficient in \eqref{eq:target} for a character of order $n/j$ is $N_j/n$.

\begin{proposition}\label{prop:minusweyl}
For both groups and all integral dominant weights,
\begin{equation}\label{eq:newfourier}
          N_j=\sum_{m\mid n} c_m(j)\sum_t w_m(t) F_t(b)\ge0
                     \qquad(j\mid n).
\end{equation}
For $|\ell|>3$ the sharp lower bounds for $N_j/\Delta$ are $15/52$ at $225$ and $6/17$ at $165$. Equality holds precisely at $(4)$ for characters of order $15$ and $165$, respectively.
\end{proposition}

\subsection{Two labels with few moving angles}

At $225$ the labels $(-1,0)$ and $(0,1)$ have ten and eleven fixed eigenvalue pairs, respectively. Taking absolute values in the sum over Weyl group cosets loses too much cancellation at these labels. Here the remaining $r=d-e$ angles are distinct. If we let the $e$ fixed pairs coalesce first, the character ratio reduces to a determinant of divided differences of size only three or two.

For each moving angle $\theta_j$ let $a_j=2-2\cos\theta_j$. In the variables $X_i=b_i^2$ the functions to be interpolated are $f_a(X)=\cos(\theta\sqrt X)$, where $a=2-2\cos\theta$. Our divided differences are given by $[X_i]f=f(X_i)$ and
\[
 [X_i,\ldots,X_k]f=
 \frac{[X_i,\ldots,X_{k-1}]f-[X_{i+1},\ldots,X_k]f}{X_i-X_k}.
\]

\begin{lemma}\label{lem:dd}
For either label,
\begin{equation}\label{eq:dd}
 \frac{|F_t|}{\Delta}=
 \frac{\left|\det\left((2l)!\,[X_1,\ldots,X_{l+1}]f_{a_j}\right)_{
             \substack{e\le l<d\\1\le j\le r}}\right|}
      {\prod_j a_j^e\,|V(a)|}.
\end{equation}
For $m=k-i+1$ we have
$R_a(i,k)=(2m-2)!\,|[X_i,\ldots,X_k]f_a|/a^{m-1}\le1$.
\end{lemma}
\begin{proof}
For fixed $b$, the coefficient of $a^l$ in $f(a)=\mathcal C_b(2-a)/2$ is
$(-1)^l\prod_{v=0}^{l-1}(b^2-v^2)/(2l)!$, by the equation
$(4a-a^2)f''+(2-a)f'+b^2f=0$, $f(0)=1$.
After halving all entries in \eqref{eq:det}, coalescence of $e$ columns at zero gives the first $e$ coefficient columns. Since the coefficient at $a^l$ is a polynomial of degree $l$ in $X=b^2$, the same triangular column operations in numerator and denominator turn these columns into $1,X,\ldots,X^{e-1}$. Passing to divided differences on successive prefixes divides each determinant, up to sign, by its Vandermonde in the squared degrees. The ratio of the two Vandermondes contributes $\Delta$, and the first $e$ columns are now unit triangular above and zero below.

For denominator degrees $d-1,\ldots,0$ the series terminate below $a^d$. A divided difference of order $l$ kills lower powers of $X$ and sends $X^l$ to one. Thus in the remaining rows the coefficient matrix in powers $a^e,\ldots,a^{d-1}$ is triangular with diagonal $(-1)^l/(2l)!$. Multiplying row $l$ in both determinants by $(2l)!$ cancels the factorials. Up to sign the denominator is now the determinant of these powers evaluated at the $a_j$, of absolute value $\prod_j a_j^e |V(a)|$, as asserted in \eqref{eq:dd}.

With one moving angle on the sublist, the ratio is $R_a(i,k)$. The strictly decreasing nonnegative degrees on this sublist minus $\rk{m}$ form a dominant integral weight, so for $m\ge2$ the compact torus trace is bounded by the dimension, including for $\SO_4$. For $m=1$ the same bound follows from $|\cos|\le1$.
\end{proof}

For $m>1$ the recursion and Lemma~\ref{lem:dd} bound $R_a(i,k)$ by
\[
 \min\left\{1,\frac{(2m-2)(2m-3)}{a(X_i-X_k)}
               \big(R_a(i+1,k)+R_a(i,k-1)\big)\right\}.
\]
The roots for orders five and nine satisfy $a^2-5a+5=0$ and $a^3-6a^2+9a-3=0$, respectively. Sign changes place one root in each $(L_j,L_j+1)/1000$, with lists $(1381,3618)$ and $(467,1652,3879)$. Beginning with the bound one for singletons, the recursion with the lower endpoints and upward rounding to multiples of $10^{-9}$ at each step gives upper bounds $R_j^*$. Expansion of \eqref{eq:dd} now yields
\begin{equation}\label{eq:ddbound}
 \frac{|F_t|}{\Delta}\le
 \frac{\sum_{\pi}\prod_{i=0}^{r-1}(L_{\pi(i)}+1)^i R_{\pi(i)}^*(1,e+i+1)}
      {\prod_{j<k}(L_k-L_j-1)},
\end{equation}
where $\pi$ assigns the angles bijectively. The powers of $1000$ in the numerator and denominator cancel. Since every difference $X_i-X_k$ for $i<k$ is nondecreasing in each gap, the recursive bounds and hence \eqref{eq:ddbound} are nonincreasing in each gap.

\subsection{The remaining rays and the sharp bounds}

In rank eight \eqref{eq:lower} suffices for all labels together. In rank thirteen we bound three sets of labels separately so that the two exceptional labels can be treated by \eqref{eq:ddbound}. The three fractions of $\Delta$ allowed for the losses sum to $71/100<1-15/52=37/52$. A signed estimate is needed only on the union of the three lists of tails where an individual bound fails.

\begin{proof}[Proof of Proposition~\ref{prop:minusweyl}]
For $165$ the caps $(12,6,4,3,3,3,3)$ in \eqref{eq:lower} cover all nonidentity labels together. The largest floor after multiplication by $10^6$ is $469672$, giving a bound below $1-6/17$ outside the remaining $277$ tails.

For $225$ the three contributions to the last sum of \eqref{eq:absbound} have the following allowances $\beta\Delta$. The last two columns count the tails considered and those still requiring the signed estimate.
\[
\begin{array}{c|l|c|r|r}
 &\mathcal S&\beta&\text{tails}&\text{retained}\\\hline
 A&(-1,0),(0,1)&31/100&25\,724&2842\\
 B&(2,0),(1,1),(-1,1),(0,2)&30/100&37\,245&1581\\
 C&\text{other nonidentity labels}&10/100&5821&510
\end{array}
\]
For $B,C$ the two lists come from the strict tail simplices of \eqref{eq:lower} with caps
\[
\begin{aligned}
 c_B&=(40,18,11,15/2,11/2,9/2,15/4,7/2,7/2,7/2,7/2,7/2),\\
 c_C&=(24,12,8,5,4,4,3,3,3,3,3,3).
\end{aligned}
\]
The corresponding maximum floors after scaling by $10^6$ are $294027$ and $91882$. For $A$ the monotonicity of \eqref{eq:ddbound} allows a different enumeration. With the gaps fixed from $x_d$ down to $x_{i+1}$, the first $x_i\ge0$ for which the $H_t$-weighted bound with all earlier gaps zero is at most $31/100$ covers every larger choice and all completions. Thus only the smaller choices of $x_i$ need be extended to $x_{i-1}$. Each cutoff is below $500$, and the list is complete after $x_2$.

A tail in a given list remains precisely when, at $a=b_2+1$, some $0\le i\le2d-2$ violates
\[
 \sum_{t\in\mathcal S}H_t\max\{-[F_t^-]_{a,i},[F_t^+]_{a,i}\}
                       <\beta[\Delta]_{a,i}.
\]
For every discarded tail the shift argument of \eqref{eq:ray} gives the required bound along the whole ray. Of the $1581$ tails retained for $B$, only $21$ are new after $A$, and $C$ adds none. The union thus has $2863$ members. Off it the total loss is at most $71\Delta/100<(1-15/52)\Delta$.

On the remaining rays we combine the signed traces as in Section~\ref{sec:rays}. Table~\ref{tab:bounds} gives the counts for all three orders. For the two minus groups the final substitutions in \eqref{eq:newfourier} give the following minima of $N_j/n$, with a dash for a weight already covered.
\[
\begin{array}{c|rrrrrrrrrrr}
 n\backslash\ell&0&(1)&(2)&(1^2)&(3)&(2,1)&(1^3)&(4)&(3,1)&(2,2)&(1^4)\\\hline
 225&0&0&0&0&0&0&0&30&81&50&-\\
 165&0&0&0&0&1&2&1&8&-&-&5
\end{array}
\]
The equality case $(4)$ for $225$ illustrates the cancellation within a single row. At order $45$ the sum $\sum_t|w_{45}(t)F_t|$ is $658\,950$, yet $T_{45}=0$. The traces in increasing divisor order are
\[
 (23\,400,4743,0,8625,18,105,0,-12,0),
\]
giving $N_{15}=6750$. Comparison with the dimension formula gives the stated equality cases at $(4)$, with dimensions $23\,400$ and $3740$. The respective indices are $j=15$ and $j=1$, hence the character orders are $15$ and $165$.
\end{proof}

\begin{table}[htbp]
\centering
\caption{Signed Weyl estimates for the three groups. The cutoff column gives the maximum of $a-b_2-1$ at the first $a$ satisfying \eqref{eq:ray}. The last three columns count admissible weights before the cutoff, those requiring \eqref{eq:condition}, and those requiring all numerators.}\label{tab:bounds}
\smallskip
\begin{tabular}{@{}rcrrrrr@{}}
\toprule
$n$&$\gamma$&rays&cutoff&below cutoff&\eqref{eq:condition}&all $N_j$\\\midrule
231&$211/1235$&1233&16&69&62&10\\
225&$15/52$&2863&9&896&25&10\\
165&$6/17$&277&9&48&23&9\\
\bottomrule
\end{tabular}
\end{table}

\section{Integral realization in the minus groups}\label{sec:finish}

For the minus groups the signed sums of graph modules served two purposes. Locally they kept track of the kernels needed in Section~\ref{sec:layers}. Over $\Q$ they already give the virtual permutation character needed for descent. To pass to an integral unit we must still show that this character is afforded by a module and that its $T$-fixed space meets every simple component.

\begin{proof}[Proof of Theorem~\ref{th:minus}]
Sections~\ref{sec:minus-traces} and~\ref{sec:minus-weyl} supply all three estimates of Section~\ref{sec:layers}. Thus at every prime there is a lattice of character $\Theta$ free of rank one on $\Z_pG$. Since $M$ is a signed sum of rational permutation modules, local existence at $2$ excludes negative rational multiplicities as in Proposition~\ref{prop:rational}. We obtain $V$ with regular $G$-restriction and the prescribed local spans.

In $\C\otimes_\Q V^T$ each nontrivial irreducible $\chi$ occurs at least $\chi(1)(1/n-K\epsilon)>0$ times by Proposition~\ref{prop:minus-cross}, and the trivial character once. Hence $e_T$ has full central support in $\End_{\Q G}(V)$ with corner in $\End_{\Q\Gamma}(V)$. Simplicity gives the Eichler condition. The semilocal argument of Proposition~\ref{prop:integral} and \cite[Lemma~6.1]{EM} now give a full $\Z\Gamma$-lattice free of rank one on $\Z G$.

In a regular basis $\tau$ acts by right multiplication by a unit. Equation~\eqref{eq:graphrows} gives zero trace at $(1,z)$ for all $z\ne1$, so the order is exactly $n$. The average of the trace over $G$ gives augmentation one. The inverse-class formula of Section~1 recovers all prescribed partial augmentations since the classes are inversion-stable. Proposition~\ref{prop:minus-absence} proves the required exclusion.
\end{proof}

The rational search of Section~\ref{sec:select} applies to the signed graph sums of Section~\ref{sec:graphs}. To fix matrix coordinates we complete a hyperbolic basis by an anisotropic plane with norm form $x^2-\nu y^2$, where $\nu$ is the least positive nonsquare in the prime field. This specifies the units without tabulating their coefficients.

For both units $u$ the distinction between conjugacy over $\Z_pG$ and over $\Q_pG$ in Section~\ref{sec:local} persists at every $p\mid n$. For $165$ the masses of $w_{165}$ at orders $55,33,15$ are $1,11,-10$, respectively. For $225$ we use $\tau^{15}$ of order $15$. Equation~\eqref{eq:graphrows} gives $w_{15}(0,1)=-5$ at a $3$-regular class and $w_{15}(2,0)=9$ at a $5$-regular class. In each case we have a nonzero trace at a $p$-regular group element paired with an external element whose $p$-part generates $C_p$. Thus $u^{n/p}$ cannot be conjugate to a group element by a unit of $\Z_pG$.

For the rational comparison let $r$ be the full $p$-part of $n$. The rows $w_d$ for $d\mid r$ are point masses on the classes of $g^{r/d}$, where $g$ represents the class in $w_r$. In particular the blocks at $9$ and $25$ give the prescribed classes at $3$ and $5$ on powering. The same character argument as in Section~\ref{sec:local} gives conjugacy of $u^{n/r}$ to $g$ over $\Q G$ and over $\Q_pG$.

\section{Varying the rank, the field and the order}\label{sec:extensions}

Multiplying our unit by an element of coprime order on a new commuting block is straightforward. The difficulty is to keep the product order out of the group. A torus may carry several primary powers in a single block, freeing a plane on which to change the sign. Even without saving dimension, a combined block may have the very sign needed to realize the order.

\subsection{When several powers fit in one block}

The signed torus description of orthogonal spectra (compare Buturlakin \cite[Corollaries~8 and~9 of the preprint]{But}) lets us test for both possibilities. We give the argument for odd orders, which are unaffected by passage to the projective quotient.

Let $N>1$ be odd and prime to the odd field size $Q$. For each maximal prime power $P$ in $N$ put
\[
 k_P=\min\{k>0:Q^k\equiv\pm1\pmod P\},\qquad
 Q^{k_P}\equiv s_P\pmod P,\quad s_P\in\{1,-1\}.
\]
We call $k_P^{s_P}$ the signed length of $P$, using superscripts $+,-$.
For $f=\operatorname{ord}_P(Q)$ it is $f^+$ if $f$ is odd and $(f/2)^-$ otherwise, since $-1$ is the unique involution modulo $P$. A torus factor of length $b$ and sign $s$ carries precisely the powers in
\[
 \mathcal A(b,s)=\{P:P\mid Q^b-s\}
   =\{P:k_P\mid b,\ s_P^{\,b/k_P}=s\}.
\]
Here $P$ ranges over the specified maximal powers. The positive factor acts on a degree-$b$ field and its dual. The negative factor acts by norm-one multiplication on the quadratic extension of this field. Both are cyclic. Conversely, the inverse-orbit description in Section~\ref{sec:graphs} places every nontrivial semisimple block in such a factor. The fixed space has even dimension and may be decomposed into planes. Odd-order isometries lie in $\Omega$, and an odd-order projective element has a lift of the same order since the scalar kernel has order at most two.

\begin{lemma}\label{lem:packing}
Put $D=\sum_P k_P\ge4$ and $\sigma=-\prod_P s_P$. Then $N$ is absent from $\POm^\sigma_{2D}(Q)$ if and only if for every $1\le b\le D$ and both signs $s$,
\begin{equation}\label{eq:packing}
 \sum_{P\in\mathcal A(b,s)} k_P\le b,\qquad
 \text{with equality only if }\prod_{P\in\mathcal A(b,s)}s_P=s .
\end{equation}
When $N$ is absent, every proper divisor occurs if and only if
$k_{P/p}<k_P$ for each $P=p^a$, where $k_1=0$.
\end{lemma}
\begin{proof}
If the sum exceeds $b$, a single block of length $b$ can replace the indicated separate blocks and leave a plane on which to adjust the sign. Equality with the opposite sign already gives the required change. In either case the cyclic factors provide an element of order $N$.

Conversely, suppose \eqref{eq:packing} holds and a torus carries $N$. Assigning each $P$ to one factor carrying it gives a sum of assigned lengths at most the length of that factor. Since both totals are $D$, every factor attains equality. In particular every maximal power carried by a factor must be assigned to it. The equality clause in \eqref{eq:packing} then forces the product of the factor signs to be $\prod_P s_P$, contrary to the choice of $\sigma$.

Lowering a power at a strict drop frees a plane. If there is no drop, $a\ge2$ and reduction modulo $P/p$ preserves the sign at the common minimal length. Every factor carrying $P/p$ then carries $P$, so $N/p$ is still absent. These maximal proper divisors determine the assertion for all proper divisors.
\end{proof}

In small sets of powers one can detect every obstruction by comparing two lengths at a time. The limit on the size of the set comes from a sum of reciprocals.

\begin{lemma}\label{lem:pairs}
For at most eight maximal powers, \eqref{eq:packing} is equivalent to the following pairwise conditions:
\begin{enumerate}
\item the lengths are distinct,
\item if $k_P\mid k_R$ for $P\ne R$, then $s_P^{\,k_R/k_P}\ne s_R$.
\end{enumerate}
Eight is best possible for this test in general.
\end{lemma}
\begin{proof}
If the second condition fails the longer factor carries both powers. Equal lengths $k$ with opposite signs can be replaced by a single $(2k)^+$, reversing the sign. Thus both conditions are necessary regardless of the number of powers.

Conversely, assume the pairwise conditions. For a factor carrying between two and eight powers we prove strict inequality in \eqref{eq:packing} by induction on their number. The quotients $a_P=b/k_P$ are distinct integers greater than one, since $a_P=1$ would violate the second condition with any other power in the factor. We need to show that $\sum_P 1/a_P<1$ for the powers in this factor.

Only the quotient $2$ requires the induction hypothesis. If $a_R=2$, then $s=+$ and $b$ is even, forcing all the other $a_P$ to be even as well. Indeed, an odd quotient would imply $s_P=+$ and $k_P$ even, whereas a minimal length of sign $+$ is odd. Thus each other $k_P$ divides $b/2=k_R$ and the second condition forces all these powers into the factor of length $b/2$ and sign $-s_R$. Their lengths sum to less than $b/2$ by induction, or by distinctness if only one remains. Adding $k_R$ gives the strict inequality.

If no quotient equals two, the $a_P$ are either all even (a positive factor of even length) or all odd. In the even case $\sum 1/a_P\le\sum_{j=2}^{9}1/(2j)<1$. In the odd case all signs equal $s$, so no $a_P$ divides another. Without $3$ the first eight odd integers starting at $5$ give a sum of reciprocals less than one. With $3$ we must omit its larger multiples, giving
\[
 \sum_P\frac1{a_P}\le
 \frac13+\frac15+\frac17+\frac1{11}+\frac1{13}+
 \frac1{17}+\frac1{19}+\frac1{23}
 =\frac{111429982}{111546435}<1 .
\]
Thus $\sum k_P<b$ whenever at least two powers are carried, and for a single power \eqref{eq:packing} follows from minimality.

For sharpness let $b$ be the product of the eight displayed primes and $29$. Zsigmondy's theorem \cite{Zsigmondy} supplies for each prime $a\mid b$ a prime of Frobenius degree $b/a$. We use the theorem only for odd $Q$ and degrees greater than two. All nine lengths have positive sign and are pairwise incomparable under divisibility. Yet adding $1/29$ makes the displayed sum exceed one, and the single factor $b^+$ carries all nine primes.
\end{proof}

\subsection{Adjoining blocks to the two minus groups}

For either triple $(Q,d,n)$ of Theorem~\ref{th:family} the original signed lengths are
\[
 225:\quad 3^-,10^-,\qquad
 165:\quad 1^-,2^-,5^+ .
\]
Suppose $N=nm$ with $m$ odd and coprime to $nQ$. For $D=\sum_{P} k_P$ and $\sigma=-\prod_{P}s_P$, where $P$ runs over the maximal prime powers of $N$, we have
\[
 N\in\omega\bigl(V(\Z[\POm^\sigma_{2D}(Q)])\bigr).
\]
Indeed, for each new power $P$ a block of type $k_P^{s_P}$ contains a cyclic subgroup of order $P$. Orthogonal sum embeds the original matrix group and these cyclic groups as a direct product in $\Omega$. The embedding survives passage to the projective quotient even for $\sigma=+$, since $-I$ on the original minus summand does not belong to its $\Omega$. Independence of the group basis gives an injection of integral group rings. The unit constructed in Section~\ref{sec:finish} commutes with the generators of the new cyclic factors, so their product has order $N$ by coprimality. For the other ambient sign the separate blocks realize $N$ in the group itself.

Thus Lemma~\ref{lem:packing} gives an exact test for a minimally missing order in this construction. The strict drops in length hold for the original powers by Section~\ref{sec:graphs} and are automatic for added primes of exponent one. For higher powers the drop can fail even when the sign obstruction persists. For example, $Q_1\equiv80\pmod{169}$ gives $k_{13}=k_{169}=6$ with negative sign. The lengths $3^-,10^-,6^-$ pass Lemma~\ref{lem:pairs}, so $225\cdot13^2$ and its proper divisor $225\cdot13$ are both absent in $\POm^+_{38}(Q_1)$.

\begin{proof}[Proof of Theorem~\ref{th:family}]
For each $L$, the order of $Q$ modulo $r_L$ divides $L$. Order one would give $r_L\mid Q-1$ and $r_L\mid L$ by the geometric sum, contrary to hypothesis. Thus the degree is $L$, giving distinct new primes of lengths $L^+$. The ambient sign is minus.

In fact the argument works for primes of any pairwise coprime odd degrees $L>1$ with $L\ne3$ for $225$ and $5\nmid L$ for $165$. For composite $L$ we require exact degree $L$, available by Zsigmondy's theorem. Any one new length together with the original lengths passes Lemma~\ref{lem:pairs}. This settles \eqref{eq:packing} for factors carrying at most one new prime.

A factor carrying two or more new primes has length at least the product of their degrees. Already $5\cdot7>5+7+13$ for $225$ and $3\cdot7>3+7+8$ for $165$, using the two smallest possible degrees in each case. Increasing a degree or adjoining further degrees only increases the difference between product and sum. Hence the length exceeds their sum plus $d$, as needed. This covers arbitrary finite sets, including the empty set, and infinitely many primes $L$ satisfy the original hypotheses.
\end{proof}

For instance, $(L,r_L)=(23,47)$ and $(29,59)$ work for either field in Theorem~\ref{th:family}. A third choice is $(19,229)$ for $Q_1$ and $(31,373)$ for $Q_2$. An independent check of every subset of these three choices uses signed torus partitions. At rank zero the initial pair is $(+,1)$, and adjoining a block of length $k$ and sign $s=\pm1$ replaces $(\sigma,b)$ by
\[
             \big(\sigma s,\operatorname{lcm}(b,\gcd(n',Q^k-s))\big).
\]
This records the part dividing $n'$ in the exponent of the torus. Identity planes can be assigned either sign.

\subsection{The attainable ranks}

To prescribe the rank as well as the sign we must write the increment $t$ as a sum of compatible signed lengths over the fixed field. The exceptional lists in Theorem~\ref{th:ranks} refer only to the case $\sum_{r\in\mathcal R}k_r=t$, where the minimal lengths account for the entire increment.

\begin{proof}[Proof of Theorem~\ref{th:ranks}]
The pairwise conditions of Lemma~\ref{lem:pairs} are necessary for any number of added primes and suffice for our constructions, which use at most six primes in total. A positive length $k^+$ requires $k$ odd and a prime of degree $k$, whereas $k^-$ uses degree $2k$. All required degrees greater than two are available by Zsigmondy's theorem, and $11\mid Q_1-1$ supplies $1^+$ at $Q_1$. The chosen degrees differ from those of the original primes. Since the old blocks have product of signs plus, the group has minus type for an even number of new negative blocks and plus type otherwise. In particular $t=0$ recovers minus type.

For $225$ comparison with $3^-,10^-$ permits the following single additions.
\[
\begin{array}{c|l}
 +& k\text{ odd},\ k\ne3\\
 -& k>1\text{ odd},\ 3\nmid k,\quad\text{or}\\
  & k\text{ even},\ k\ne2,\ k\not\equiv10\pmod{20}.
\end{array}
\]
Indeed two negative lengths conflict precisely when one is an odd multiple of the other, while opposite signs conflict only at equal lengths.

For minus type an allowed positive length suffices by itself, while $4^-,6^-$ give $t=10$. For even $t\ge12$ two odd lengths of sign $+$ suffice if we keep them close enough to exclude divisibility. With $h=t/2$, the choices $h\pm1$ for even $h$ and $h\pm2$ for odd $h$ are at least five. Since their ratio is strictly between one and three, neither divides the other.

For plus type a single allowed negative length suffices. The odd increments $t\ge9$ can also be obtained from $4^-,(t-4)^+$. For $t\equiv10\pmod{20}$ with $t\ge30$, one of $a=1,5$ makes $3\nmid t-a$, so $a^+,(t-a)^-$ work.

Conversely, two positive lengths cost at least twelve since $1^+$ excludes every other positive length, and two negative lengths cost at least nine. This excludes the listed minus cases. For plus type the least negative length is four. At $t=10$ only one negative and one positive length could work, leaving just $5^-,5^+$, which conflict.

For $165$ the existing lengths $1^-,2^-,5^+$ permit exactly $k^+$ for odd $k>1$ prime to five, and $k^-$ for $4\mid k$. A single allowed positive length gives minus type. At odd multiples of five $t\ge15$, subtracting $4+8$ leaves an allowed positive length, so $4^-,8^-,(t-12)^+$ work. For $t=10,12,14$ the respective choices are
\[
 (3^+,7^+),\quad (4^-,8^-),\quad (3^+,11^+).
\]
For even $t\ge16$ we again seek positive lengths $h-a,h+a$ about $h=t/2$. The offsets $\{1,3\}$ for even $h$ and $\{2,4\}$ for odd $h$ give odd lengths. Within either pair the offsets are distinct up to sign modulo five, so one avoids multiples of five in both positions. The smaller length exceeds one and the larger is less than three times the smaller, precluding divisibility as before.

For plus type the negative block can absorb any positive multiple of four. The positive blocks in the following lists supply the required residue.
\[
\begin{array}{c|c|l}
 t\bmod4&\text{range}&\text{added blocks}\\\hline
 0&t\ge4&t^-\\
 1&t\ge13&9^+,(t-9)^-\\
 2&t\ge14&3^+,7^+,(t-10)^-\\
 3&t\ge7&3^+,(t-3)^-
\end{array}
\]
Two positive lengths cost at least ten and two negative lengths at least twelve. Hence below nine the only minus possibilities are $0,3,7$. Up through ten, plus type requires a single negative length with at most one positive length, giving only $4,7,8$.

The bounds on the number of additions are sharp. For $225$ one needs two at $t=10$ in minus type. For $165$ one needs three at $t=14$ in plus type, since a lone negative length is divisible by four and adding one positive length gives an odd sum.
\end{proof}

\subsection{Field extensions and simultaneous missing orders}

We now fix the rank, sign, characteristic and order, varying only the extension degree. The obstruction persists precisely when the extension leaves the relevant Frobenius subgroups unchanged.

\begin{corollary}\label{cor:fields}
For each of the three base groups with field size $Q$ and missing order $n$, replace $Q$ by $Q^a$ in the same dimension and type, where $a$ is a positive integer. The order $n$ is minimally missing exactly when
\[
 \gcd(a,\operatorname{ord}_n(Q))=1,\qquad
 \operatorname{ord}_n(Q)=
 \begin{cases}
 30&n=231,\\
 60&n=225,\\
 20&n=165 .
 \end{cases}
\]
\end{corollary}
\begin{proof}
In the coprime case $a$ is odd, so a nonsquare stays nonsquare and the form retains its sign. Products of reflections and their spinor norms show that extension of scalars embeds the original $\Omega$ in the new one. The scalar kernel pulls back to exactly the original scalar kernel, so the group-ring unit persists. The Frobenius subgroups on roots of order dividing $n$ are unchanged, giving the same exclusion, and all proper divisors still occur.

In general a degree $f$ becomes $f/\gcd(a,f)$, so no minimal length increases. At $225$ a factor $3$ of $a$ shortens the nine-block and a factor $2$ or $5$ shortens the twenty-five-block. At $165$ a factor $2$ or $5$ shortens the five- or eleven-block, respectively. At $231$ a factor $3$ or $5$ shortens the seven- or eleven-block. Any shortening leaves room to adjust the sign. The one remaining noncoprime case occurs for $231$ when $a$ is even and prime to $15$. All three blocks are then split, again giving the order in the group.
\end{proof}

The characteristic can also vary. For each base pair $(Q,n)$ the order $n$ is minimally missing in the same dimension and type over every prime field of size $q\ge10^{80}$ with $q\equiv Q\pmod{4n}$. The congruence preserves the Frobenius orbits, signs and central quotient. The graph and Weyl calculations use only the prescribed eigenvalue multisets.

In the minus groups the bound $|G|\le q^{26^2}$ gives $\log_2 q$ in place of $400$ in \eqref{eq:minusroot}. Since $x\mapsto(\log_2 x)/(x+1)$ decreases for $x\ge10^{80}$ and $10^{80}<2^{400}$, we have
\[
 \frac{4\cdot26^2\log_2 q}{q+1}+\frac{100}{q-1}
 \le \frac{4\cdot26^2\cdot400}{10^{80}+1}+\frac{100}{10^{80}-1}
 <10^{-60}.
\]
In the split group \eqref{eq:root} still gives the required bound with $\delta=10^5/q$. For the root strings in all three groups we have $2M<q$ and $q-h>R_0hM$ already at $10^{80}$, since the number of roots is $R_0\le312$, the greatest root height is $h\le23$ and $M\le10^{54}$. The resulting trace bounds outside the bottom alcove are independent of $q$. Thus the local constructions and integral descent apply throughout these progressions. Since $\gcd(Q,4n)=1$, Dirichlet's theorem supplies infinitely many such primes in each case.

Returning to fixed characteristic, we can arrange for many squarefree orders to be minimally missing in one group. In the Gruenberg--Kegel complex \cite{Cameron} a finite set of primes is a face if the product of its members is an element order. We use the same definition for the unit group. Starting with $165$, Theorem~\ref{th:family} gives minimal nonfaces of every size at least three that become faces in the unit group. To obtain many of a prescribed size at the same rank, we put several primes in each new cyclic factor.

\begin{corollary}\label{cor:many}
For every integer $k\ge4$ and each sign $\sigma$ there is a rank $D$ such that for every positive integer $s$ the simple group
\[
                  \POm^\sigma_{2D}(Q_2^{\,7^{s-1}})
\]
has a set of $s^{k-3}$ minimally missing squarefree orders, each with exactly $k$ prime factors. The least common multiple of the orders in this set occurs in the normalized units. For $k=4$ one can take $D=11$ in minus type and $D=12$ in plus type.
\end{corollary}
\begin{proof}
The $k-3$ new blocks determine $D$ independently of $s$. The first block fixes the ambient sign. It has type $3^+$ for a minus group and $4^-$ for a plus group. The others have distinct positive prime lengths greater than thirteen, and $D$ is eight plus the sum of the new lengths. Corollary~\ref{cor:fields} preserves the base example of order $165$ over the displayed field with its signed lengths unchanged. The pair test holds with any one new block. A factor carrying new primes from two or more different blocks has length at least the product of the corresponding block lengths, greater than their sum plus eight.

The choice of extension degree ensures that a block of Frobenius degree $f$ admits at least $s$ distinct primes of that same degree over the displayed field. Indeed, for $0\le j<s$ Zsigmondy's theorem supplies a primitive prime divisor of $Q_2^{f7^j}-1$. The degrees over the prime field are all distinct and different from $2,4,5$, but each $f7^j$ becomes $f$ over the extension since $7\nmid f$. All $s$ primes of the block therefore occur in its cyclic factor. Multiplying the base unit by an element of order their product in each factor realizes the full least common multiple by the embedding above.

The chosen vertices fall into the singletons $\{3\},\{5\},\{11\}$ and the $k-3$ sets of new primes. Choosing one prime per part gives an absent order by Lemma~\ref{lem:packing} and the length bounds just proved. Omitting a whole part frees a plane to adjust the sign, even if every other part is taken in full. Thus precisely the $s^{k-3}$ choices of one prime per part are minimal nonfaces on these vertices.
\end{proof}

\subsection{Multiplying an order by a cyclic wreath product}

In the wreath product a full turn of the top cycle multiplies copies of the unit in separate factors. For a group element over a generator of the top group, the corresponding turn would have to produce the missing order in a single copy of $G$. Only a power of the top cycle with several orbits can avoid this obstruction.

\begin{proposition}\label{prop:wreath}
Suppose $n$ is minimally missing in a finite group $G$ and has at least two distinct prime divisors. Put $W=G\wr C_m$ for $m\ge1$ and $h=\gcd(m,\exp(G)/n)$. Then $V(\Z W)$ contains a unit of order $mn$ whose support contains no element of that order. Every proper divisor of $mn$ occurs in $W$, and
\[
 mn\in\omega(W)\quad\Longleftrightarrow\quad
 nt\in\omega(G^t)\ \text{for some }t>1\text{ dividing }h .
\]
Thus $mn$ is minimally missing precisely when $h=1$, or when $h=2$ and $2n\notin\omega(G^2)$.
\end{proposition}
\begin{proof}
Each maximal prime power in $n$ is a proper divisor, so $n\mid\exp(G)$. Let $\tau$ generate the top group and let $u_i$ be the copy in the $i$th factor of a normalized unit of order $n$. Then $v=u_1\tau$ maps to $\tau$ under projection to $\Z C_m$, and $v^m=\prod_i u_i$ has order $n$ by commutativity and projection to the first factor. Thus $|v|=mn$. Each term in its support has the form $(g,1,\ldots,1)\tau$ of order $m|g|\ne mn$.

An element over $\tau^j$ has $t=\gcd(m,j)$ cycles of length $m/t$. Its $(m/t)$th power has on each cycle the cyclic rotations of the product of its entries, all conjugate in $G$. Its order is therefore $m/t$ times the least common multiple of the orders of the $t$ products. We can prescribe these products independently, with at most one nonidentity entry per cycle, and every $t\mid m$ occurs. Thus $mn$ occurs exactly when such a list has least common multiple $nt$. This forces $nt\mid\exp(G)$ and hence $t\mid h$, while $t=1$ is excluded by the absence of $n$ from $G$.

Since $n$ has at least two prime divisors it factors as $AB$ with $A,B>1$ coprime. For $p\mid n$ prime, a full cycle with product of order $n/p$ realizes $mn/p$. For a prime $p\mid m$ with $p\nmid n$, the same order is obtained from $p$ cycles with products of orders $A,B$ and the rest trivial. This accounts for all maximal proper divisors.

It remains to explain why two cycles are exceptional. If $h>2$, it has a divisor $t$ equal to an odd prime or to $4$. When the underlying prime divides $n$, let $P$ be its full power in $n$. Since $tn\mid\exp(G)$, the prime power $tP$ occurs as an element order in $G$, and so does the proper divisor $n/P$. Otherwise the three orders $t,A,B$ fit on distinct cycles since $t\ge3$. In either case their least common multiple is $tn$. For $h=2$ there is just one possible choice, $t=2$, so the answer depends on whether $2n$ occurs in $G^2$.
\end{proof}

For our three orthogonal groups the exceptional case $h=2$ can be decided using a commuting involution.

\begin{proof}[Proof of Theorem~\ref{th:wreath}]
For $231$ any two prime blocks of Section~\ref{sec:classes} leave room for a plane of either sign, and for $225$ and $165$ Theorem~\ref{th:family} applies with the empty set. Thus all three base orders are minimally missing. In each group the block for the full $3$-part $P$ of $n$ has an orthogonal complement containing a split four-space. Acting by $-I$ there and trivially elsewhere gives a nonscalar involution of trivial spinor norm. It commutes with the block, giving order $2P$ also in the projective group. Together with order $n/P$ in a second copy this yields $2n\in\omega(G^2)$. Hence Proposition~\ref{prop:wreath} leaves precisely $h=1$ for minimal absence.

For each maximal prime power $P=p^a$ of $n$, the table gives the signed length at the next power $pP$ for the original field in Theorems~\ref{th:main} and~\ref{th:minus}.
\[
\begin{array}{c|c|l}
 n&d&pP:k_{pP}^{s_{pP}}\\\hline
 225&13&27:9^-,\quad125:50^-\\
 165&8 &9:1^-,\quad25:10^-,\quad121:55^+\\
 231&9 &9:1^-,\quad49:21^+,\quad121:55^+
\end{array}
\]
Each first length is strictly below the rank, leaving room for either sign, and all other lengths exceed the rank. Hence among the primes dividing $n$ only $3$ divides $\exp(G)/n$. For $m$ supported on these primes the criterion $h=1$ therefore reduces to $3\nmid m$. For instance, with $m=3$ at $n=225$ the orders $27$ and $25$ in separate factors already give $675$.
\end{proof}

The support assertion of Proposition~\ref{prop:wreath} survives even when an overgroup contains elements of the missing order. For every multiple $k$ of any of $165,225,231$, all sufficiently large alternating groups admit a normalized integral unit of order $k$ with zero coefficient at every element of order $k$. Indeed two copies of the regular permutation action of $W$ and additional fixed points embed $W$ in these groups, which themselves contain a product of two disjoint $k$-cycles.

The total coefficient at order $k$ is zero, so some other order has nonzero total. This answers the General Bovdi Problem and the Kimmerle Problem of \cite[\S\S1--2]{MDR} negatively for these units. Even after a further embedding the unit cannot be rationally conjugate to a group element, since the coefficient sum at a given order takes the same value on $xy$ and $yx$ by bilinearity and conjugacy of the corresponding group products.

\section{A rank bound for the sign construction}\label{sec:min}

When the natural module descends to the group, its trivial cyclic multiplicity explains why the primary blocks should fill the space exactly. For disjoint primary blocks the trace differs from $2d$ by a sum of contributions from the individual coordinates. Each prescribed primitive block of order $P$ replaces $\phi(P)$ fixed eigenvalues by nontrivial ones. Averaging over the cycle thus gives trivial multiplicity
\[
                        m_{\rm triv}=2d-\sum_P\phi(P).
\]
Reducing the rank by one from equality would already make this multiplicity negative. The sign obstruction allows equality, and the exterior powers give a further restriction even then.

\begin{proposition}\label{prop:rank}
The least absolute rank is eight under the following hypotheses.
\begin{enumerate}
\item The group is a projective omega group of even dimension over an odd field of characteristic prime to the odd target order. The order has at least three distinct prime factors, or is $p^a q^b$ for distinct primes with $a,b\ge2$.
\item For each maximal prime power $P$ in the order, one orbit up to inversion contains all primitive $P$th roots once. These blocks fill the space, so $d=\sum_P\phi(P)/2$. The order is absent and the product of these signs is wrong for the space.
\item The power rows have integer coefficients and use only disjoint primary blocks and fixed vectors. They have mass one, zero identity coefficient away from order one, and support on orders dividing the row order. Aggregating by natural eigenvalue multiplicities gives rows indexed by external order. Each primary projection is unit mass at the corresponding power of its prescribed block. The aggregate rows satisfy the classwise power congruences modulo each prime.
\item The cyclic Fourier multiplicities on defining-characteristic representations are nonnegative integers.
\end{enumerate}
\end{proposition}

\begin{proof}
The example at $165$ in Theorem~\ref{th:minus} attains rank eight by the block and row calculations in Section~\ref{sec:graphs} and the defining-characteristic estimates in Sections~\ref{sec:minus-traces} and~\ref{sec:minus-weyl}. To see what can occur below eight, we first consider the sum $\sum_P\phi(P)/2$ alone. The smallest block sums are $3+10$ for two repeated odd primes and $1+2+3$ for three distinct odd primes. Replacing $7$ by $11$ or $3$ by $9$ raises the latter sum to eight, and four primes cost more. Thus only $105=3\cdot5\cdot7$ at rank six remains to be excluded.

The orbit requirement forces the field size to have multiplicative order four modulo $5$ and three or six modulo $7$. If the degrees at $3,7$ are $1,3$, a split block of half-dimension three carries $21$. For degrees $2,6$ a minus block of the same size carries $21$, since the third power gives inversion at both primes. Either choice leaves room for the five-block and a spare plane to adjust the sign. Thus the three- and seven-blocks have opposite signs. The five-block has minus sign, forcing the space itself to have minus sign. In rank six this places $-I$ outside $\Omega$ over every odd field. In particular the natural module and all its exterior powers are available on the matrix group.

As before, $\lab{abc}$ counts the three-, five- and seven-blocks, now of total half-dimension $a+2b+3c$. Coprime powering preserves the aggregates, and powering by one of the primes deletes its coordinate even if a class splits. Three nonzero coordinates would force the wrong sign. Allowing fixed dimension zero, the possible two-coordinate labels are contained in
\[
  \lab{011},\ \lab{101},\ \lab{110},\ \lab{120},\ \lab{201},\,
  \lab{210},\ \lab{301},\ \lab{310},\ \lab{410}.
\]
The remaining possibility $\lab{220}$ of cost six has plus sign. Allowing every listed choice can only weaken the test.

As at order $231$, restriction to a proper subgroup will constrain the unknown traces. Here the subgroup of order $35$ is particularly useful because the primes $5,7$ admit just one two-coordinate label, namely $\lab{011}$. If its coefficient is $c$, the marginals force the singleton coefficients at $\lab{010}$ and $\lab{001}$ to be $1-c$ and all other singleton coefficients to vanish. Mass one and zero identity coefficient give $c+2(1-c)=1$, so $w_{35}=[\lab{011}]$. Thus the traces on this subgroup are known before we determine the other mixed rows.

As in Section~\ref{sec:rows}, the multiplicity of a cyclic character depends only on its order, since the traces themselves depend only on the order of the element. Let $m_k(o)$ be the multiplicity of each character of order $o$ of $C_{105}$ on the $k$th exterior power, computed from the rows. Additivity on composition factors allows us to use these tests even when the exterior power is reducible. For a regular integral double action the order of the external cycle is invertible in defining characteristic, so averaging gives projectivity and projective duality gives nonnegative integral multiplicities.

For $t=(a,b,c)=(t_3,t_5,t_7)$ the exterior trace is
\[
 F_k(t)=[X^k](1+X)^{12-2a-4b-6c}
       \prod_{s\in\{3,5,7\}}\left(\frac{1+X^s}{1+X}\right)^{t_s}.
\]
We extend $F_k$ linearly to rows. At orders $1,5,7,35$ we obtain
\[
\begin{array}{c|rrrr}
 k\backslash o&1&5&7&35\\ \hline
 2&66&21&10&0\\
 3&220&35&10&0\\
 5&792&22&1&1
\end{array}
\]
and we shall need just four multiplicities,
\[
        A=m_2(1),\qquad B=m_2(5),\qquad C=m_3(5),\qquad D=m_5(1).
\]
A character of order $o=1$ or $5$ on $C_{35}$ has one extension of order $o$ and two of order $3o$. Fourier inversion on $C_{35}$ amounts to pairing the rows of the table with $(1,4,6,24)/35$ or $(1,-1,6,-6)/35$, respectively. Hence
\[
\begin{aligned}
 A+2m_2(3)&=6, & B+2m_2(15)&=3,\\
 C+2m_3(15)&=7, & D+2m_5(3)&=26.
\end{aligned}
\]
In particular
\[
 0\le A\le6,\qquad B\in\{1,3\},\qquad 0\le C\le7,\qquad 0\le D\le26.
\]

These intervals are short enough that it suffices to know two residues. Both are independent of the remaining free entries in the mixed rows. We shall show that the power congruences force
\[
 A-2B\equiv4\pmod{12},\qquad
 D-6A-12B-4C\equiv-14\pmod{72}.
\]
To see how the free entries affect the four multiplicities, let $e_s$ denote the label with a single block at $s$. For a row with active primes $S$, the reference row
\[
                  \sum_{s\in S}\delta_{e_s}+(1-|S|)\delta_0
\]
has the required primary projections and mass. Every row with these projections and mass differs from it by a sum of multiples of
\[
                  R_t=\delta_t-\delta_{t'}-\delta_{t''}+\delta_0,
\]
where $t',t''$ retain the two nonzero coordinates of $t$ one at a time. Indeed, matching the pair entries determines the remaining singleton entries by the projections and the identity entry by mass. If $t$ uses primes $p,q$ and omits $r$, the coefficients of $R_t$ at orders $105$ and $pq$ are $x_t$ and $x_t+r y_t$ with $x_t,y_t\in\Z$, by deletion modulo $r$. These eighteen integer parameters describe a larger set than we need, since we have yet to impose the vanishing of the four mixed rows at the identity.

The reference rows give $(A,B,C,D)=(-38,9,37,-922)$. Indeed the trivial multiplicity starts at $F_k(0)$ and receives
$(s-1)(F_k(e_s)-F_k(0))/s$ from each prime $s$. For order five only the increment at $s=5$ survives, with multiplier $-1/5$ in place of $4/5$.

For a pair $t$ the common factor in the increments is
$U_k(t)=\phi(pq)F_k(R_t)/(pq)$. Direct coefficient extraction gives
\[
\begin{array}{c|rrrrrrrrr}
 t&\lab{011}&\lab{101}&\lab{110}&\lab{120}&\lab{201}&\lab{210}&\lab{301}&\lab{310}&\lab{410}\\ \hline
 U_2&24&12&8&16&24&16&36&24&32\\
 U_3&120&72&56&72&108&88&108&96&80\\
 U_5&528&360&328&336&432&392&432&408&376
\end{array}
\]
For $m_k(1)$ the two row coefficients enter with relative weights $r-1$ and $1$. In fact the increment is
\[
 \frac{\phi(pq)}{105}F_k(R_t)\big((r-1)x_t+x_t+r y_t\big)
       =U_k(t)(x_t+y_t).
\]
For $m_k(5)$ the increment is
\[
 \begin{cases}
 -U_k(t)(x_t+y_t)/4,&5\mid pq,\\
 U_k(t)y_t,&r=5.
 \end{cases}
\]
Indeed the factor $4$ at five becomes $-1$ in both rows in the first case, and only in the full row in the second, where the $x_t$ terms cancel.

For $5\mid pq$ the coefficients of $x_t+y_t$ in $A-2B$ and $D-6A-12B-4C$ are therefore $3U_2/2$ and $U_5-3U_2+U_3$, respectively. When $r=5$ the coefficients of $x_t$ and $y_t$ are $U_2,-U_2$ in the first combination and $U_5-6U_2,U_5-18U_2-4U_3$ in the second. In each column of the table these increments are divisible by $12$ in the first combination and by $72$ in the second. The residues are therefore those of the reference values $-56$ and $-950$.

Now $-6\le A-2B\le4$, so the first congruence forces $A-2B=4$, hence $A=6$ and $B=1$. The second becomes $D\equiv34+4C\pmod{72}$. As $0\le C\le7$, the least nonnegative residue lies between $34$ and $62$, contradicting $D\le26$.
\end{proof}

The minimum in Proposition~\ref{prop:rank} concerns only the stated sign construction. None of the examples or their extensions depends on the rank-six exclusion.

\begingroup
\small
\subsection*{Scope of verification}

The exact-arithmetic program \texttt{verify.py} checks the prime certificates, orbit lengths, signed graphs, power rows, fibre congruences and numerical inequalities. Among the small character calculations it checks the trace $-28$ for $S_8$, the exterior-square multiplicities for Table~\ref{tab:rows} and the multiplicity $-16$ on the fifth exterior power of the covering group. Section~\ref{sec:rows} derives the two remaining exterior-square traces from \eqref{eq:single} and shows directly why $\widehat w_{231}$ fails on the fourth exterior power.

For the short images of Section~\ref{sec:quotient} the program recomputes the sums $-24,10$ and the corresponding values $8/25,-2/9$. On class labels it checks the first equality $Z=u+pV_{H,1}$ in \eqref{eq:regularZ}. The second follows from \eqref{eq:d0} and \eqref{eq:correct}, and the error bounds in \eqref{eq:witness} use Section~\ref{sec:minus-traces}.

For Table~\ref{tab:bounds} the program checks the tail bounds and polynomial inequalities on $4373$ rays. It compares the two determinant formulas at every label for the $1013$ individual weights below the cutoffs. Of these, $110$ require the estimate fixing the $3$-part and $29$ require full Fourier inversion, giving $242$ numerators. The passage from these finite inequalities to all weights is proved in Sections~\ref{sec:weyl} and~\ref{sec:minus-weyl}.

For Section~\ref{sec:extensions} the program tests all eight subsets of the three added blocks for each field, rank increments through ten, the reciprocal sums in Lemma~\ref{lem:pairs}, all residue classes of the extension periods $30,60,20$ and the signed lengths at the next prime powers.

There is a separate computational check of the rank-six exclusion. For the seventeen partitions of sizes two through five in type $D_6$, all seventeen partitions have last coordinate zero, so the minus alternant vanishes even on labels with no fixed plane; the determinant formula therefore gives the same trace on every class of the aggregate. The program bounds the numerator at each of the eight character orders $o$ between $0$ and $105\lfloor\Delta/\phi(o)\rfloor$. With the four identity equations this gives $140$ constraints on the eighteen integer parameters. Integer elimination rejects the system in $22$ search nodes including the root. The proof by two congruences above does not use this calculation.

The character estimates, projective splittings, integral descent, termination of the searches and general family results are proved in the text.
\par\endgroup

\section*{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript drafting.

\end{document}